\pdfoutput=1
\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amssymb,mathpazo,graphicx,microtype,geometry,xcolor,booktabs,tikz}
\definecolor{ink}{HTML}{173C54}
\definecolor{deepgreen}{HTML}{006B60}
\definecolor{midgrey}{HTML}{475E6D}
\tikzset{dot/.style={circle,fill=ink,inner sep=1.75pt},
 hub/.style={circle,draw=ink,fill=white,inner sep=2.3pt,line width=.9pt},
 ed/.style={draw=ink,line width=.85pt},
 mov/.style={draw=deepgreen,line width=1.1pt},
 lab/.style={fill=white,inner sep=2.1pt}}
\newcommand{\movev}[2]{#1{\;\color{midgrey}\to\;}{\color{deepgreen}#2}}
\usepackage[colorlinks=true,urlcolor=deepgreen,citecolor=ink,linkcolor=ink,pdfauthor={Mingchang Liu},pdftitle={Counting antimagic labelings of large connected graphs}]{hyperref}
\newcommand{\one}{\mathbf{1}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\res}{\mathbb Z_N}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}

\title[Counting antimagic labelings]{Counting antimagic labelings of large connected graphs}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
We count antimagic labelings of all sufficiently large connected
simple graphs. Label the \(m\) edges of such a graph
\(G\) uniformly at random with \(1,\ldots,m\). The probability \(p(G)\)
that the vertex sums are distinct is at least \(\exp(-Cqn/m)\),
where \(n\) is the order of \(G\), \(q\) is the number of nonleaves
and \(C\) is an absolute constant. This proves the Hartsfield--Ringel
conjecture for all sufficiently large connected graphs.
The exponent has the right order
if a positive fraction of the nonleaves have bounded degree.
For \(m/n\to\infty\) we determine the asymptotic minimum of
\(\log p(G)\) for given \(n\) and \(m\).
\end{abstract}
\maketitle
\section{Introduction}

Number the edges of a star with \(1,\ldots,m\) in any order.
If \(m\ge2\), the sums at the vertices are all different. Subdivide
one edge and try a random numbering. Now only about half the
numberings work. To see this, let \(m\) denote the new number of
edges and \(x,y\) the labels at the new vertex. For \(m\ge5\) the
center sum is at least \(\binom m2>2m-1\), so the only question is
whether \(x+y\) occurs at a leaf. It does exactly when \(x+y\le m\).

Hartsfield and Ringel \cite[pp.~109--110]{HR} called a graph
\emph{antimagic} if some numbering of its edges gives distinct
vertex sums. They conjectured that every connected graph other than
\(K_2\) is antimagic and singled out the case of trees. We prove
their conjecture for all sufficiently large connected graphs.

Throughout, \(G\) is a finite simple graph of order \(n\) and size
\(m\), connected with \(n\ge3\) unless stated otherwise. Write
\(d(v)\) for the degree of \(v\). Under a bijection
\(\varphi:E(G)\to\{1,\ldots,m\}\) the sum at \(v\) is
\(s(v)=\sum_{e\ni v}\varphi(e)\). A pair \(u,v\) with \(s(u)=s(v)\)
is a \emph{tie}. Let \(a(G)\) count the bijections without ties
and put \(p(G)=a(G)/m!\).

If \(q\) vertices are nonleaves, at most \(qn\) pairs can tie.
A nonadjacent pair of fixed degrees, one of them at least two, ties
with probability of order \(1/m\). This suggests the scale \(qn/m\)
for \(-\log p(G)\).

\begin{theorem}\label{main}
There are absolute constants \(C,n_0>0\) such that every connected
simple graph \(G\) of order \(n\ge n_0\), with \(m\) edges and \(q\)
nonleaves, satisfies
\[
                        p(G)\ge \exp(-Cqn/m).
\]
For each \(0<\delta\le1\) and \(D\ge2\) there are \(c>0\) and
\(n_1\ge n_0\) such that \(p(G)\le\exp(-cqn/m)\) if \(n\ge n_1\)
and at least \(\delta q\) nonleaves have degree at most \(D\).
\end{theorem}

For paths \(p(P_n)=\exp(-\Theta(n))\). On trees with boundedly
many nonleaves the probability stays bounded away from zero. In
all cases \(\log a(G)\sim m\log m\). Section~\ref{dense} gives
explicit bounds for \(m\ge120n\) or \(n\ge10^4q\). We obtain no
explicit \(n_0\) in general.

\subsection*{The extremal problem}
Which connected graphs have the fewest antimagic labelings?
For \(n-1\le m\le\binom n2\), let \(p(n,m)\) be the minimum of
\(p(G)\) over connected graphs of order \(n\) and size \(m\).
All logarithms are natural, and limits are taken as \(n\to\infty\).

\begin{theorem}\label{rate}
If \(m=O(n)\), then \(-\log p(n,m)=\Theta(n^2/m)\).
If \(m/n\to\infty\), then
\[
       -\log p(n,m)\sim R(n,m)
       :=\frac{(n-\sqrt{2m})^2}{3m}+\sqrt{\frac{3}{\pi n}}.
\]
\end{theorem}

One construction explains both terms. Join every vertex outside
a clique of order about \(\sqrt{2m}\) to the same two clique vertices,
then trim the clique to reach \(m\) edges. Two of the new vertices
tie with probability asymptotic to \(2/(3m)\), giving the first term.
Equal-degree pairs in the clique give the second near completeness.
The terms balance when \(\binom n2-m=\Theta(n^{7/4})\).

If \(m/\binom n2\to\rho\in(0,1)\), the limiting value of \(p(n,m)\)
is \(\exp(-2(1-\sqrt\rho)^2/(3\rho))\), about \(89\%\) for \(\rho=1/2\).
On \(K_n\) the probability of \emph{failure} is asymptotic to
\(\sqrt{3/(\pi n)}\). Theorem~\ref{profile} gives the corresponding
estimate for individual graphs in terms of their degree sequences.

\subsection*{Earlier work}
Alon et al.\ \cite{Alon} proved that minimum degree at least
\(c\log n\) suffices for an absolute constant \(c\).
Deng and Yu \cite{DY} allow arbitrary vertex weights at minimum
degree seven. Eccles \cite{Eccles} proved that average degree
\(4182\) suffices if there is no isolated edge and at most one
isolated vertex. Our Corollary~\ref{arbitrary} lowers this bound
to \(240\) and allows arbitrary real vertex weights and any set of
\(m\) distinct real labels.

For the weighted problem \cite{WZ}, Matamala and Zamora
\cite[Theorem~5]{MZ} allow any set of positive real labels for
graphs containing a spanning \(K_{r,s}\) with \(r,s\ge3\).
Berikkyzy et al.\ \cite[Theorem~1.3]{BBJLR} give each edge its
own list of \(m+\lfloor4n/3\rfloor\) real labels when there are
no isolated vertices or isolated edges.

The conjecture holds for regular graphs of degree at least two
\cite{BBV,CLPZ,CLZ}. Results for large maximum degree include
\(\Delta\ge n-3\) when \(n\ge9\) \cite{Yilma} and \(\Delta=n-4\)
when \(m\ge7n\) \cite{BBP}. For trees, Kaplan, Lev and Roditty
\cite{KLR}, with the correction in \cite{LWZ}, settled the case
of at most one vertex of degree two. For odd order and at most two
such vertices, Meng \cite{Meng} distinguishes the sums even modulo
\(n\). Uyar \cite{Uyar} proves the conjecture with up to four in
either parity. Caterpillars \cite{Cater} may have arbitrarily many.

Since the first version of this paper, Gao and Shan
\cite[Theorem~1.4]{GaoShan} have proved that every connected graph
and every connected digraph of order at least \(10^{795}\) admits
an antimagic labeling. For trees, Ulyanov \cite{Ulyanov} gives the
threshold \(10^{32}+1\), with distinct sums even modulo the order
when the order is odd.

For a fixed graph, Beck and Zaslavsky \cite[\S7]{BZ} count labelings
as the interval of labels varies. Our \(a(G)\) is their strong
antimagic enumerator \(A^{*\circ}(m+1)\) at the shortest possible
interval. Hughes \cite{Hughes} gives a deletion identity for regular
graphs and extremal counts for trees through order ten.

\subsection*{The two counting arguments}
When \(m\ge120n\), three swaps of labels can remove a specified
tie without creating any new ones. Counting the exchanges in both
directions gives the lower bound in Theorem~\ref{main}. For
\(m/n\to\infty\), a related comparison lets us estimate the probability
of a tie even after excluding many others. Readers interested in
the extremal problem in this range can go from Section~\ref{dense}
directly to Section~\ref{extremal}.

Even on a path, labeling the edges from left to right can leave
no choice near the end. We cut the path into short pieces and label
most of them at once by a hypergraph matching. The unused labels
can go in any order on edges set aside for this purpose, a freedom
essential to the count. Sections~\ref{packing}--\ref{anchors} develop
this argument on forests. When almost every edge meets a vertex of
large degree, we use pairs of permutations instead.
\section{Exchanging labels}\label{dense}

Suppose \(s(u)=s(z)\) and \(uv\) misses \(z\). Any change to the
label of \(uv\) breaks the tie if it leaves all other edges at
\(u,z\) alone. It is also easy to undo. The unchanged sum at \(z\)
tells us the old sum at \(u\), hence the old label on \(uv\).
Where can we put this label without creating a new tie? We put it
on the middle edge of a three-edge path and use the two outer
edges to adjust the sums at the internal vertices.

Previously assigned labels contribute fixed vertex weights.
Sums already complete give forbidden values.

\begin{lemma}\label{exchange}
Let a simple graph \(H\) have \(h\) vertices and \(b\) edges, with no isolated
vertices or isolated edges. Fix real vertex weights and a set of
\(t_0\) forbidden values. Assign \(b\) distinct real labels uniformly
to the edges. Add each vertex weight to its sum to get its total.

An event specifies that two given totals agree or that a given total
takes a specified forbidden value. If \(b\ge120(h+t_0)>0\), then,
conditional on avoiding any family of these events, the probability
of avoiding \(s\) further events is at least \(\exp(-400s/b)\).
In particular at least \(b!\exp(-400h(h+t_0)/b)\) assignments
avoid all the events.

\end{lemma}

\begin{proof}
Fix one further event \(E\). We give weights to exchanges that
destroy \(E\) without creating a new event. Each assignment realizing
\(E\) sends out weight at least \(b^3/400\), and each assignment
receives weight at most \(b^2\). Restricting to assignments that
avoid the previous events, we get a ratio of at most \(400/b\)
between those realizing \(E\) and those avoiding it. The conditional
probability of avoiding \(E\) is at least \(1/(1+400/b)\ge e^{-400/b}\).
Multiply these bounds over at most \(h(h+t_0)\) events.

Write \(s_v,l_e\) for the original totals and edge labels. If
\(E\) specifies the total at \(u\), fix any edge \(f=uv\).
For a tie, name the tied vertices \(u,z\) so that some edge \(f=uv\)
misses \(z\). This is possible because the two incidence sets are
nonempty and distinct. Fix these choices using only \(H\) and \(E\).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
  \draw[ed]  (0,0)--node[lab]{$\movev{l_1}{\mu_1}$}(123,0);
  \draw[mov,line width=1.3pt] (123,0)--node[lab]{$\movev{L}{\lambda}$}(246,0);
  \draw[ed]  (246,0)--node[lab]{$\movev{l_2}{\mu_2}$}(369,0);
  \foreach \x/\l in {0/c,123/a,246/{a'},369/{c'}}{
    \node[dot] at (\x,0){};
    \node[anchor=base] at (\x,-14){$\l$};}
  \draw[ed]  (20,43)--node[lab]{$\movev{\mu_1}{l_1}$}(103,43);
  \draw[mov,line width=1.3pt] (143,43)--node[lab]{$\movev{\lambda}{L}$}(226,43);
  \draw[ed]  (266,43)--node[lab]{$\movev{\mu_2}{l_2}$}(349,43);
  \foreach \x in {20,103,143,226,266,349}{\node[dot] at (\x,43){};}
  \node[anchor=base] at (143,29){$u$};
  \node[anchor=base] at (226,29){$v$};
  \foreach \x/\l in {61.5/{g_1},184.5/f,307.5/{g_2}}{
    \node[anchor=base,font=\footnotesize] at (\x,54){edge \(\l\)};}
\end{tikzpicture}
\caption{Swap the labels on \(f\) and \(aa'\), then each outer pair
as indicated by the arrows. For a tie, \(z\) is off the diagram
and keeps its sum.}\label{fg:six}
\end{figure}

Put \(Q=h+t_0\). An edge \emph{rejects} a label if replacing its
label by that one would give either endpoint an original or forbidden
total. As each edge rejects at most \(2Q\) labels, at most \(12Q\)
labels are rejected by \(b/6\) or more edges.

We first choose the path \(caa'c'\) in Figure~\ref{fg:six}. Delete
the edges meeting \(u,v\) or \(z\) (when present), those whose labels
\(f\) rejects and those carrying one of the at most \(12Q\) labels
just counted. Repeatedly delete vertices of degree below ten. This
removes at most \(r\le3h+2Q+12Q+9h\le26Q\) edges altogether.
Write \(D_a,d_a\) for the original and remaining degrees. We require
\(d_a\ge D_a/2\) at both ends of the middle edge. This excludes
at most \(2r\) more choices, since \(\sum_a(D_a-d_a)=2r\).

Let \(\lambda=l_f\), \(L=l_{aa'}\). After the middle swap the total
at \(a\) is \(s_a-L+\lambda\). The next swap changes the totals at
\(a\) and \(c\) by the same amount, so we need \(s_c\ne s_a-L+\lambda\).
Require at least \(d_a/2\) remaining neighbors to satisfy this
inequality, and likewise at \(a'\). At each vertex at most one
middle edge fails the test, since a strict majority of equal neighbor
totals determines \(L\). There remain at least \(b-3r-h\ge b/3\)
choices for \(aa'\).

Orient \(aa'\) by a fixed rule and choose \(c,c'\) in order,
keeping the four vertices distinct. Give the exchange weight
\(1/(D_aD_{a'})\). For each middle edge the outer choices contribute
at least
\[
             \frac{(d_a/2-1)(d_{a'}/2-2)}{D_aD_{a'}}\ge0.03.
\]

After swapping on \(f,aa'\), treat the two outer edges in turn.
For \(ac\) with label \(l\), take a fresh edge \(g\) of label
\(\mu\). The two totals at \(a,c\) become \(B_1+\mu,B_2+\mu\),
where \(B_1=s_a-L-l+\lambda\ne s_c-l=B_2\).
An endpoint \(y\) of \(g\) gets total \(s_y-\mu+l\).
We count the exclusions for either outer swap.

\begin{itemize}
\item Edges meeting the path, \(f,z\) or the earlier fresh edge
account for at most \(9h\) choices. Fewer than \(b/6\) edges reject \(l\).
\item There are at most six new totals already fixed. At \(y\)
each excludes at most one incident edge, at a cost of at most \(6h\).
\item At most \(2Q+12\) labels \(\mu\) give either \(B_i+\mu\)
an original, forbidden or already fixed total. Equality with the new
total at \(y\) requires \(s_y-2\mu=B_i-l\), excluding at most \(2h\)
further choices.
\end{itemize}
The sum is at most \(b/6+19Q+12\le b/2\). The only ties that can
persist among the changed vertices are between the ends of \(f\)
or of a fresh edge. No new event occurs, and \(E\) disappears.
The outgoing weight is at least \((b/3)\cdot0.03\cdot(b/2)^2=b^3/400\).

Conversely, the output determines the initial total \(\theta\) at
\(u\), either from \(E\) or from \(z\). Since \(f\) now carries \(L\),
its old label was \(\theta+L-s_u^{\rm new}\). This label locates
\(aa'\). The weights of all outer choices sum to at most one,
since we used the original degrees. The two fresh edges, for which
there are at most \(b^2\) ordered choices, then determine the input.
\end{proof}

For \(m\ge120n\), omitting pairs of leaves from the list of events
gives
\[
        p(G)\ge \exp\left(-\frac{400}{m}
          \left[\binom n2-\binom{n-q}2\right]\right)
               \ge \exp(-400qn/m).
\]
Allowing weights and a forbidden value also gives the following
answer to Eccles's question on arbitrary sets of positive integer
labels \cite[\S6, Questions~1 and~2]{Eccles}.

\begin{corollary}\label{arbitrary}
Let \(G\) be a simple graph, possibly disconnected, of average
degree at least \(240\), with no isolated edge and at most one
isolated vertex. For any real vertex weights and any \(m\) distinct
real edge labels, at least \(m!\exp(-400n^2/m)\) bijections give
pairwise distinct totals.
\end{corollary}
\begin{proof}
If there is an isolated vertex, delete it and forbid its weight.
Apply Lemma~\ref{exchange} with \(b=m\) and \(h+t_0=n\).
\end{proof}

\subsection*{Graphs with few nonleaves}
Suppose now that \(n\ge10^4q\). It is enough to make all nonleaf
sums distinct and greater than \(m\). The second requirement is
easy to arrange. Select two incident edges at each nonleaf and let
\(A\) be their union. If some vertex \(z\) has at least \(8q\) leaf
edges outside \(A\), take \(8q\) of these for \(B\). Otherwise take
any \(1320q\) leaf edges outside \(A\), of which there are at least
\(n-3q\).

With \(b=|A\cup B|\le1322q\le m/4\), the probability that all \(b\)
labels exceed \(m/2\) is at least \(4^{-b}\). Condition on this event
and fix the labels elsewhere. The selected labels are uniformly
permuted, and every nonleaf sum exceeds \(m\).

In the first case the sum at \(z\) is a constant minus the sum of
the labels on edges of \(A\) missing \(z\), since all labels left
for \(B\) go to \(z\). Its coefficients on \(A\) are therefore
\(0,-1\). All other nonleaves have distinct incidence rows on \(A\),
each containing at least two ones. This makes every difference
of nonleaf sums nonconstant. Assign the labels on \(A\) in a fixed
order, avoiding equality at the last variable with nonzero coefficient
in each difference. Each variable occurs in at most three sums, excluding at
most \(3q\) of at least \(8q\) available labels.
Every order on \(B\) works. The conditional probability of success
is at least \((5/8)^{|A|}\).

In the second case we can make the selected graph dense simply by
identifying leaves. List the leaf edges of \(A\cup B\) in groups
by parent and assign their leaf endpoints cyclically to \(10q\)
new vertices. No parent contributes more than \(8q+1\) edges,
so the graph is simple. Each new vertex receives at least \(132\)
edges and each nonleaf retains at least two. We have \(b\ge120(11q)\).
Using the fixed contributions as weights, Lemma~\ref{exchange}
gives conditional probability at least
\(\exp(-400(11q)^2/b)\ge\exp(-37q)\). Splitting the new vertices
back into leaves preserves all nonleaf sums. In either case
\[
                p(G)\ge 4^{-1322q}e^{-37q}\ge e^{-1900q}.
\]
When \(m<120n\), this suffices since \(q<120qn/m\).

\subsection*{A converse at bounded degrees}
Expose sums at mutually nonadjacent vertices and require a second
set of vertices to avoid them. The first set may consist entirely of
leaves.

Fix \(D\ge2\). Let \(b\) count the vertices of degrees \(2,\ldots,D\)
and \(\ell=n-q\) the leaves. If \(b\ge1\) and \(b+\ell\) is
sufficiently large in terms of \(D\), we claim that
\begin{equation}\label{manylow}
                -\log p(G)\ge c_D\, b(b+\ell)/m
\end{equation}
for some \(c_D>0\). Choose \(k=\lceil\epsilon b\rceil\) vertices
of degrees \(2,\ldots,D\), then \(s=\lfloor\epsilon(b+\ell)\rfloor\)
more of degrees at most \(D\), all pairwise nonadjacent.
Greedy choice works for \(0<\epsilon<1/(2D+2)\). Each choice
excludes at most \(D+1\) vertices, while \(k-1<\epsilon b\) and
\(k+s-1<2\epsilon(b+\ell)\).

The incident edge sets are disjoint. Expose their labels one vertex
at a time, starting with the \(s\) vertices chosen last. Whatever
the history, a vertex of degree \(2\le r\le D\) has probability
at least \(c/m\) of taking any prescribed integer sum in
\(I=[m/2,3m/4]\), for some \(c=c(D)>0\). Choosing the first
\(r-1\) labels in \([m/(4r),m/(2r)]\) puts the required last label
in \([m/(2r),5m/8]\). Of the \(\Omega_D(m^{r-1})\) tuples, those
with a repetition number \(O_D(m^{r-2})\), as do those containing
any one previously used label. There are only \(O_D(\epsilon m)\)
such labels, so choose \(\epsilon\) sufficiently small in terms of \(D\).
For a leaf, \(I\) still contains \(\Omega(m)\) available labels.
Reducing \(c\) if necessary, every vertex tested has probability at
least \(c\) of a sum in \(I\).

Let \(B\) count the sums in \(I\) among the first \(s\) vertices.
If a tie has occurred we have already failed. Otherwise each of the
last \(k\) sums must miss \(B\) distinct integers. With \(x=ck/m\),
\[
  p(G)\le \E(1-cB/m)^k\le \E e^{-xB}
       \le (1-c(1-e^{-x}))^s\le\exp(-\Omega_D(ks/m)).
\]
For the third inequality condition successively on the first \(s\)
exposures. Each hit multiplies the exponential by \(e^{-x}\).
The last inequality uses \(x=O(1)\). This proves~\eqref{manylow},
since \(k\ge\epsilon b\) and \(s\ge\epsilon(b+\ell)/2\).
If \(b\ge\delta q\), then \(b+\ell\ge\delta n\), giving the
asserted upper bound even for bounded \(q\).

When \(m=O(n)\), we have \(-\log p(G)=\Theta(n)\) precisely for
\(q=\Theta(n)\). In this case the nonleaves have bounded average
degree, and necessity follows from the lower bound in Theorem~\ref{main}.

For every such \(m\ge n-1\), take \(L=\lfloor n/2\rfloor\) and attach
a path of length \(L\) to a connected graph on \(n-L\) vertices with
\(m-L\) edges. This is possible for large \(n\) and supplies \(L-1\)
vertices of degree two. Together with the general lower bound this
proves the first assertion of Theorem~\ref{rate}.
\section{Counting on a forest}\label{packing}

We have still to prove the lower bound for \(m<Mn\), \(M=120\),
and \(q>n/10^4\). Here \(qn/m=\Theta(n)\), so it suffices to count
\(n^m e^{-O(n)}\) antimagic labelings. For any bounded number of
integers \(0\le r_i\le Mn\), Stirling's formula gives
\begin{equation}\label{factorials}
          \prod_i r_i! = n^{\sum_i r_i}\exp(O(n)),
\end{equation}
since \(x\log x\) is bounded on \((0,M]\).

If the bound fails, some sequence with \(n\to\infty\) satisfies
\(-\log p(G)/n\to\infty\), allowing \(p(G)=0\). It suffices to
obtain \(p(G)\ge e^{-Kn}\) on a subsequence for some fixed \(K\).
Thus we may assume that the proportions used below converge, taking
diagonal subsequences for integer degree thresholds. We call a
quantity \emph{linear} if it is \(\Theta(n)\), and write \(x\ll y\)
if \(x>0\) is sufficiently small in terms of \(y\) and the constants
already fixed.

Write \(\ell=n-q\) for the number of leaves and \(\beta=m-n+1\)
for the number of edges outside a spanning tree. Table~\ref{tb:cases}
lists three cases in which we label a forest. In the remaining case
almost every edge has an endpoint of large degree
(Section~\ref{hubs}).

We shall distinguish most sums modulo \(N=\Theta(n)\). If an edge
completes a sum \(j+x\), then a set \(C\) of allowed sums gives
\(|C|\) possible residues for \(x\), whatever \(j\) is. Distinct
residues give distinct integer sums. When \(N\) is close to \(n\)
we shall sometimes use two different integers in the same class.

In each case we hold back \(s\) edges. A hypergraph matching
labels most of the forest, and a reserve of labels lets us finish
it one edge at a time. Only then do we assign the \(s\) remaining
labels to the held edges, usually by a bipartite matching. The
cases differ in how we make room for the sums they produce.

\begin{table}[!ht]
\centering
\caption{Where the last sums come from. In the first row a linear
number of edges must also have both ends of bounded degree.}\label{tb:cases}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Case & Edges held until last & Available sums\\
\midrule
\S\ref{surplus}\quad \(\ell=o(n),\ \beta=\Theta(n)\)
  & An induced matching & Two spare sets of residues, \(N>n\)\\
\S\ref{leaves}\quad \(\ell=\Theta(n)\)
  & Leaf edges & Sums larger than the leaf labels\\
\S\ref{anchors}\quad \(\ell+\beta=o(n)\)
  & Edges on long paths & Both \(c\) and \(n+c\) for the same residue\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Cutting the forest}
The edges we label at the first two stages lie in a forest \(T\),
apart from some auxiliary edges specified below. In \(\res=\Z/N\Z\)
we must distinguish the sums
\begin{equation}\label{row}
                         w_v+\sum_{e\in E(T):\,e\ni v}x_e
                              \pmod N,
\end{equation}
where \(w_v\) is a fixed offset from the preliminary labeling and
\(x_e\) is the residue of the label on \(e\). At an endpoint of a
held edge this is a partial sum.

Postpone the sums at a small set \(X\) of vertices. A \emph{block}
consists of a component of \(T-X\) and its edges to \(X\).
Labeling the block determines all sums in that component. For
instance, the left block in Figure~\ref{fg:forest} contributes
\(w_a+y\) and \(w_v+x+y\).

The matching selects whole blocks. It leaves as many unused labels
as there are edges in missed blocks, with no control over which labels
they are. To accommodate them we set aside \emph{guards}, edges
whose endpoints each have another edge yet to be labeled. Each guard used in this way frees
a reserve label for a missed edge. If \(u\) edges are missed, the
\(u!\) orders on the first \(u\) guards recover the factor \(n^u\)
up to an exponential by~\eqref{factorials}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=33pt,y=1pt,font=\small,
 br/.style={draw=midgrey,line width=.55pt}]
\foreach \i in {2,5,8}{
 \fill[ink!9,rounded corners=3pt] (\i-.17,-7) rectangle (\i+2.17,8);}
\draw[ed] (0,0)--node[above=1pt]{\(y\)}(1,0)--node[above=1pt]{\(x\)}(2,0);
\foreach \i in {2,3,5,6,8,9,10,11}
  {\draw[ed,dash pattern=on 3pt off 2pt] (\i,0)--(\i+1,0);}
\foreach \i in {4,7}{
  \draw[mov,line width=1.65pt] (\i,0)--(\i+1,0);
  \node[anchor=base,font=\footnotesize,text=deepgreen] at (\i+.5,6){guard};}
\foreach \i in {0,1}{\node[dot] at (\i,0){};}
\foreach \i in {2,...,12}{\node[hub] at (\i,0){};}
\foreach \i/\l in {0/a,1/v}{\node[anchor=base] at (\i,-16){\(\l\)};}
\foreach \i/\s in {0/selected,10/missed}{
 \draw[br] (\i,16)--(\i,20)--(\i+2,20)--(\i+2,16);
 \node[anchor=base,font=\footnotesize] at (\i+1,25){\s\ block};}
\draw[br] (11,35)--(11,41)--(4.5,41);
\foreach \i in {4.5,7.5}{\draw[br,-latex] (\i,41)--(\i,17);}
\node[anchor=base,font=\footnotesize,text=midgrey] at (7.75,46)
 {two unused labels in either order};
\draw[br] (2,-11)--(2,-15)--(5.7,-15) (6.3,-15)--(10,-15)--(10,-11);
\node[anchor=base] at (6,-18){\(X\)};
\end{tikzpicture}
\caption{Only the two filled vertices have their sums fixed by the
matching. After labeling the guards, each vertex of \(X\) still lies
on one of the three shaded paths. The reserve supplies labels for
the eight dashed edges.}\label{fg:forest}
\end{figure}

The last edge of a component completes two sums at once. If the
two partial sums agree, no label will separate them. We therefore
keep a second edge free in each component, so that we can avoid
such an equality.

Choose \(g=\lfloor\tau n\rfloor\) guards, where \(\tau>0\) is
small. We require \(T\) to have linearly many edges and each component
to have at least two edges even after we remove all guards in \(T\).
Their endpoints and any other vertices marked in the applications
give \(O(\tau n)+o(n)\) marks in all.

Mark also the at most \(\tau n\) vertices of \(T\) of degree above
\(2M/\tau\) in \(G\). Root each tree and work upwards. Whenever the
remaining subtree at a vertex has at least \(1/\tau\) vertices, mark
its root and put the subtree aside. This adds at most \(\tau n\)
marks. For each marked vertex choose a two-edge path containing it
and avoiding the guards. Let \(X\) be the union of their vertex sets. These paths ensure that when
the guards have been used, every vertex in \(X\) still belongs to
a component with at least two free edges. With \(e(F)=|E(F)|\),
\[
        |X|=O(\tau n)+o(n),\qquad f=e(T[X])\le |X|,\qquad b=e(T)-f .
\]
The \(b\) edges in the blocks form a linear set for \(\tau\) small.
Each block contains fewer than \(1/\tau\) vertices outside \(X\),
of degree at most \(2M/\tau\), and hence \(O(M/\tau^2)\) edges.

\subsection{The matching}
The \(b\) block labels have distinct residues forming a set \(A\).
Each vertex outside \(X\) is assigned one of boundedly many sets
of allowed sums. A \emph{position} is a residue in the label set
or in one of the sum sets, all taken as separate copies. Where sums
may agree across copies the application must distinguish their final
values.

Make a hypergraph on the blocks and the positions. A legal labeling
of one block gives a hyperedge consisting of the block and the
positions it uses, with none repeated. For the left block of
Figure~\ref{fg:forest} these are the label positions \(x,y\)
and the sum positions \(w_a+y,w_v+x+y\). Disjoint hyperedges
label different blocks without competing for a label or a sum.
We keep parallel edges distinct.

To count such labelings we need the available sets to behave like
random sets under a bounded number of linear constraints. More
precisely, let \(L_1,\ldots,L_r\) be distinct affine forms on
\(\res^j\) with nonzero linear parts. The dimensions, number of
forms and integer coefficients are bounded, but the constant terms
are arbitrary. For any sets \(C_i\) from our family, possibly repeated,
with \(p_i=|C_i|/N\), we require uniformly
\begin{equation}\label{flat}
    \#\{x:L_i(x)\in C_i\text{ for all }i\}
       =N^j\prod_i p_i+o(N^j).
\end{equation}
There is a further obstruction. In the left block a choice of \(y\)
forces the sum \(w_a+y\). If many leaves have the same offset,
their blocks compete for the same pairs of positions.

\begin{lemma}\label{bulk}
Suppose the sets of labels and sums have densities bounded away from
zero and satisfy~\eqref{flat}. Each copy for sums has at least as many
positions as vertices assigned to it, up to \(o(n)\). Among vertices
of degree one in \(T\) outside \(X\), no offset \(w_v\) occurs more
than \(o(n)\) times. For each fixed \(\gamma>0\) and some
\(0\le u\le\gamma n\), there are at least
\[
                         n^{b-u}\exp(-O_\gamma(n))
\]
matchings leaving exactly \(u\) edges of the forest blocks unlabeled.
\end{lemma}

\begin{proof}
We need to control both the demand for each position and the demand
for two positions together. With nonnegative weights on the hyperedges,
call the total weight through a vertex or pair its \emph{load}. We
use the following form of Kahn's theorem \cite[Theorem~1.5]{Kahn}.

\smallskip
\noindent\emph{In a hypergraph of bounded rank, suppose the vertex
loads are at most one, the pair loads are \(o(1)\) and the total
weight is \(W\to\infty\). Then there is a matching of size at least
\((1-o(1))W\).}

\smallskip
The weights form a fractional matching. We may sum the weights of
parallel edges before applying the theorem. For the constant
objective \(1\), its moment condition reduces to \(W=o(W^2)\).

There are \(t=\Theta(n)\) blocks. We construct a fractional matching
of weight \(t-o(n)\), then apply the theorem after random thinning.
A large matching survives with probability bounded below, although
any particular large matching is very unlikely to do so.

\smallskip
\noindent\textit{The fractional matching.}
Discard the \(o(n)\) blocks with a degree-one offset zero, still
counting them in \(t,b\). In a block with \(e\) edges the labels
and sums are affine forms in the \(e\) labels. Two vertex sums have
distinct nonempty supports, since equal supports would give a
two-vertex component. Only a label and the sum at a leaf of \(T\)
can have equal support, and these differ by a nonzero offset.
Give each legal assignment weight
\[
                         N^{-e}\prod_i p_i^{-1},
\]
with one factor for each label and sum. This is \(O(n^{-e})\).
By~\eqref{flat} each remaining block has load \(1+o(1)\), since
excluding repeated positions costs \(O(N^{e-1})\) choices.

Consider next the load at a position \(z\) in a set of density \(p\).
Fixing one form there eliminates one variable, which suggests a
contribution of \(1/(pN)\). Two exceptions are visible
in Figure~\ref{fg:forest}. On setting \(y=z\), the sum \(w_v+x+z\)
coincides with \(x\) if \(z=-w_v\). Also, the sum \(w_a+z\) is fixed
for \emph{every} \(z\).

In general, if two nonconstant forms coincide after the substitution,
the linear part of their difference is a multiple of the fixed row.
The multiplier must be \(1\) or \(-1\), since the rows have entries
zero or one and forms with the same linear part have different constants.
Each pair therefore rules out at most one \(z\), so discarding all
such assignments costs \(O(1/N)\) weight per block.

In the second exception, fixing a label also fixes a leaf sum or
conversely. There can be at most one such partner. If its required
set is \(C\) of density \(p_C\), the contribution is at most
\[
            \frac{1+o(1)}{pN}\cdot\frac{\one_C(z\pm w_v)}{p_C},
\]
with \(+\) for a fixed label and \(-\) for a fixed sum. This follows
by applying~\eqref{flat} to the remaining forms, possibly none.
Without a partner the second factor is one, so every position has
load \(O(1)\).

Group the paired forms by their copies and those of their partners.
In one group put \(g=\one_C-p_C\), and let \(m_a\) count the offsets
equal to \(a\). By~\eqref{flat}, \(\sum_z g(z)g(z+a)=o(n)\)
uniformly for \(a\ne0\). Expanding the square, we obtain
\[
 \sum_z\left(\sum_v g(z\pm w_v)\right)^2
   \le O(N)\sum_a m_a^2+o(n^3)=o(n^3),
\]
since \(\max_a m_a=o(n)\) and \(\sum_a m_a=O(n)\).
Thus for all but \(o(n)\) positions the second factor can be replaced
by one at a total error \(o(1)\) in the load. The discarded positions
cost \(o(n)\) weight. Since at most \(pN+o(n)\) forms use this copy,
the remaining loads are at most \(1+o(1)\).

Two forms with distinct supports have a two-column minor of
determinant \(\pm1\), so fixing both costs \(O(N^{-2})\) weight
per block. With identical supports their two values determine a
leaf offset, giving only \(o(n)\) contributions of size \(O(1/N)\).
A block and a position have joint load \(O(1/N)\). Scaling down by
a factor \(1+o(1)\) gives a fractional matching of weight \(t-o(n)\)
with all pair loads \(o(1)\).

\smallskip
\noindent\textit{Counting the matchings.}
Choose \(\epsilon>0\) so small that any \(4\epsilon t\) blocks
contain at most \(\gamma n\) edges. By Kahn's theorem there are
\(W_0,\delta>0\) such that for \(W\ge W_0\), pair loads below
\(\delta\) suffice for a matching of size \((1-\epsilon)W\) or more.

Independently retain each assignment on \(e\) edges with probability
\(K n^{-e}\), dividing its weight by that probability. Here \(K\) is a
large fixed constant. The new weights are at most \(a=O(1/K)\).
We delete assignments meeting a vertex of load above \(1+\epsilon\)
or a pair of load at least \(\delta\).

To estimate the weight deleted, write a sampled load as
\(Y=\sum_i w_i I_i\), where the \(I_i\) are independent indicators,
\(w_i\le a\) and \(\E Y=\mu\). Conditional on \(I_i=1\), the remaining
sum has mean at most \(\mu\) and variance at most \(a\mu\).
For \(a<\min(\epsilon,\delta)/2\), Chebyshev's inequality for
vertices and Markov's inequality for pairs give, respectively,
\[
 \E[Y\one_{\{Y>1+\epsilon\}}]\le 4a\mu/\epsilon^2,\qquad
 \E[Y\one_{\{Y\ge\delta\}}]\le\mu^2/(\delta-a).
\]
To obtain these bounds multiply the conditional estimates by
\(w_i\Pr(I_i=1)\) and sum. Bounded rank gives \(\sum\mu=O(t)\)
in either calculation. Since the largest pair mean is \(o(1)\),
the expected loss is below \(\epsilon t/3\) for large \(K\).

The sampled weight before deletion has variance at most \(at\).
With probability bounded below, at least \((1-2\epsilon)t\) weight
remains. Divide by \(1+\epsilon\), combine parallel edges and apply
Kahn's theorem. We obtain a matching missing at most \(4\epsilon t\)
blocks. Choose a surviving assignment for each of its hyperedges.

For some \(u\le\gamma n\), a matching leaving \(u\) forest edges
unlabeled therefore survives with probability \(\Omega(1/n)\).
Any particular such matching survives with probability at most
\(K^t n^{-(b-u)}\). The union bound gives the claim.
\end{proof}

\subsection{Choosing the sets and offsets}
If each residue independently receives a color with fixed probabilities,
the color classes satisfy~\eqref{flat} with high probability. In
Section~\ref{anchors} the colors are dependent and their probabilities
vary with the residue. We record the estimate in the form needed there.
A site is a residue in one of a bounded number of copies of \(\res\).

\begin{lemma}\label{sampling}
Suppose \(O(N)\) independent choices determine the colors, each
affecting \(O(1)\) sites. Apart from \(O(1)\) exceptional sites, the
joint probabilities of any prescribed colors at a bounded number of
distinct sites agree with the products of the proposed marginal
probabilities up to a uniform \(O(1/N)\).

For affine forms \(L_i\) as in~\eqref{flat}, distinct within each
copy, let \(I_i(z)\) indicate a prescribed color at \(z\) and let
\(p_i(z)\) be its proposed probability. For deterministic weights
\(|w(x)|\le1\), with high probability
\[
   \left|\sum_{x\in\res^j}w(x)
      \left(\prod_i I_i(L_i(x))-\prod_i p_i(L_i(x))\right)\right|
         =O(N^{j-1/5})
\]
simultaneously for any prescribed polynomial number of such sums.
Altering \(v\) sites afterwards changes a sum by \(O(vN^{j-1})\).
\end{lemma}
\begin{proof}
A site is tested at \(O(N^{j-1})\) points. The same bound holds
for coincidences of two distinct forms in one copy, since a nonzero
bounded coefficient has bounded kernel even for composite \(N\).
This proves the last assertion and bounds the error in expectation
by \(O(N^{j-1})\). Changing one independent choice costs \(O(N^{j-1})\).
By bounded differences \cite[Lemma~1.2]{McD}, a deviation of
\(N^{j-1/5}\) has probability at most
\(2\exp(-\Omega(N^{3/5}))\), which permits a union bound.
\end{proof}

For constant probabilities the one-site counts give the densities
up to \(o(1)\), so we obtain~\eqref{flat}. Changing \(o(N)\)
sites afterwards affects the count by \(o(N^j)\)
and the densities by \(o(1)\), by Lemma~\ref{sampling}.
In particular, we can prescribe color class sizes by moving
uniformly chosen surplus sites to deficient classes. Symmetry gives
a uniform partition. Taking \(w\) to be an interval indicator
restricts the count to an interval, and uniformity in the constant
terms lets us choose offsets after seeing the sets.

We shall often obtain the offset condition of Lemma~\ref{bulk}
by permuting a linear set of labels outside the forest. Suppose
that each vertex of forest degree one outside \(X\) receives a
contribution from such a permutation and each residue occurs
boundedly often among the permuted labels. Expose the other entries
at the vertex first. Its degree is bounded, so each residue has
probability \(O(1/n)\) of being the offset. The same argument works
when permuting tuples of bounded size if their possible contributions
at the vertex are distinct.

For each residue the expected number of occurrences is therefore
\(O(1)\). A transposition affects boundedly many vertices. Exposing
the permutations in order gives bounded martingale differences,
since a transposition pairs the extensions of any two choices.
Azuma's inequality \cite[Lemma~4.1]{McD} bounds the probability of a
deviation of \(n^{4/5}\) by \(2\exp(-\Omega(n^{3/5}))\). A union
bound over the residues proves the required multiplicity estimate.
\section{Completing a partial labeling}\label{completion}

As long as we can draw from a large reserve, a greedy choice
suffices. The last \(s\) edges must use every remaining label, and
for these we shall usually need a perfect matching.

\subsection{The unused labels}

Besides the \(b\) block edges and the last \(s\) edges there are
\(r\) edges to label. For guards inside \(T[X]\) we have \(r=f\)
(Section~\ref{anchors}), and for extra edges within \(X\) we have
\(r=f+g\) (Section~\ref{surplus}). Section~\ref{leaves} uses either
choice or takes the first edges of paths \(avz\) with \(a\in X\)
and \(v,z\) new and distinct for each path. Then \(r=f+2g\).

Keep \(s+r\) labels in a reserve \(R\) disjoint from \(A\).
If \(u\) block edges are missed, we have \(r+u\) edges to label
before the last step, of which \(u\) guards take the unused labels
of \(A\). We always draw exactly \(r\) times from \(R\).

Call the sums still to be determined on \(X\), the missed blocks and
the new paths \emph{late sums}. As in~\eqref{row} these include partial
sums, omitting contributions from the last \(s\) edges. Just before
labeling the last edge at \(v\), its sum has the form \(j+x\), where
\(j\) is known and \(x\) is the residue to be assigned. Its allowed
set \(C_v(j)\) may depend on \(j\). If the same edge finishes \(v,w\),
we need their shifts \(j_v,j_w\) to differ. No choice of \(x\)
can separate equal shifts.

\begin{proposition}\label{asm}
Suppose Lemma~\ref{bulk} applies. Let \(R'\subseteq R\) have distinct
residues modulo \(N\), with \(10(r+1)\le\eta n\le |R'|\) for a
constant \(\eta>0\). Assume the following for each partial labeling
counted by the lemma.
\begin{enumerate}
\item The sets \(C_v(j)\) avoid the sums already assigned in the
blocks. For any one test \(j+x\in C_v(j)\), or two simultaneous
tests with distinct shifts, at least \(\eta n\) labels \(x\in R'\)
pass.
\item On a guard path \(avz\), any unused label of \(A\) on \(av\)
gives distinct shifts at \(v,z\) for the edge \(vz\).
\end{enumerate}
There are at least \(n^{b+r}\exp(-O(n))\) assignments with the required
block sums and pairwise distinct allowed late sums. They use every
label of \(A\) and \(r\) labels of \(R'\). At each choice from \(R'\)
we may exclude a further bounded number of labels.
\end{proposition}

\begin{proof}
Choose \(\gamma\ll\tau\) in Lemma~\ref{bulk}, so that \(u\le g\).
Put the \(u\) unused labels of \(A\) on the first \(u\) guards in
any order. Label all remaining guards from \(R'\). No sum is finished
yet. Each vertex in \(X\) retains a protected path and each new
path retains its last edge. On a new path the difference between
the last two shifts is \(x_{av}+w_v-w_z\), so a choice from \(R'\)
need only exclude one value to keep the shifts distinct.

The unlabeled edges now form a forest. A missed block either meets
\(X\) or is a whole component of \(T\). Consequently every component
with edges has at least two edges, except for the new paths' last
edges, whose shifts already differ.

In each larger component choose the edge \(vw\) to be labeled last
and remove leaf edges towards it, completing one sum at a time.
The last other edge incident to \(v\) or \(w\) has coefficient
\(1\) or \(-1\) in \(j_v-j_w\). Exclude the one label making this
difference zero. We may then finish \(vw\) using the two simultaneous
tests.

In all, exactly \(r\) choices are made from \(R'\). Each previous
choice used one label and finished at most two sums, each excluding
at most two labels now. We have at least
\(\eta n-5r-1\ge\eta n/2\) choices before any further bounded
exclusions. For some \(c>0\) this gives
\begin{equation}\label{repay}
           n^{b-u}e^{-O(n)}\,u!\,(cn)^r
                 \ \ge\ n^{b+r}e^{-O(n)}
\end{equation}
by~\eqref{factorials}. Once the selected blocks are known the result
recovers every choice. The \(2^{O(n)}\) possible sets of blocks
are absorbed in the exponential factor.
\end{proof}

We are left with some \(s\)-element set \(Y\subset R\). If each
such partial labeling admits \(s!e^{-O(n)}\) completions, then
by~\eqref{repay} the total is at least \(n^{b+r+s}e^{-O(n)}\). When auxiliary random sets and
permutations succeed together with probability bounded below, we
fix sets for which a positive fraction of the permutations work.
Only the permutations are counted.

\subsection{A perfect matching with few conflicts}
On one side put the last \(s\) edges, on the other the \(s\) labels
in \(Y\). Joining an edge to an allowed label creates one or two
new sums. Regard these sums as colors on the join. We seek perfect
matchings in which no two edges share a color. The following version
of a switching argument of Coulson and Perarnau
\cite[Lemmas~5 and~6]{CP} allows any sparse relation of conflicts.

Recall the lopsided local lemma. For events \(B\) with a given
graph of dependencies, suppose the probability of \(B\), conditional
on avoiding any collection of nonneighbors, is at most \(p_B\)
whenever defined. If
\(p_B\le x_B\prod_{B'\sim B}(1-x_{B'})\), where \(0\le x_B<1\),
the probability of \(B\) given avoidance of any other events is at
most \(x_B\). This follows by induction on the number of conditions.
Drop neighbors in the numerator and use the inductive bounds to
restore them in the denominator. The probability of avoiding all events is
therefore at least \(\prod_B(1-x_B)\).

\begin{lemma}\label{match}
Fix \(0<d,\rho\le1\). Let a bipartite graph with two parts of size
\(s\) have minimum degree at least \(ds\) and density at least \(\rho\)
in every rectangle whose two sides have size at least \(ds\). Put
\(\lambda=\rho d^2\) and \(\mu=\lambda^2/128\).
If each edge conflicts with at most \(\mu s\) others, with conflicts
symmetric, then for large \(s\) there are at least \(s!\exp(-O(s))\)
conflict-free perfect matchings.
\end{lemma}

\begin{proof}
The graph has an \(r\)-factor for \(r=\lfloor\min(d,\rho)s\rfloor\).
By the max-flow criterion it suffices that sets of sizes \(x,y\)
with \(t=x+y-s>0\) span at least \(rt\) edges between them.
For \(x,y\ge ds\) there are at least \(\rho xy\ge\rho st\).
For \(x<ds\) there are at least \(x(ds-x+t)\ge ds\,t\), and
similarly for \(y<ds\). The van der Waerden permanent bound
\cite[Theorem~1]{Falikman} applied to the factor gives at least
\(s!(r/s)^s\) perfect matchings.

Choose a perfect matching uniformly in the original graph.
Each disjoint pair of conflicting edges specifies a bad event.
Join two events if they share a vertex. The maximum degree is at
most \(4\mu s^2\). Fix an event with edges \(e_1,e_2\) and condition
on avoiding any family of its nonneighbors, assuming this event
has positive probability.

For a matching \(M\) containing \(e=(a,b)\), there are at least
\(\lambda s^2\) edges \((c,z)\) in
\(M^{-1}(N(a))\times M(N(b))\). With \(a,c,M^{-1}(z)\) distinct,
replace the matching edges at these three vertices by
\[
                     (a,M(c)),\quad(c,z),\quad(M^{-1}(z),b).
\]
Only the middle edge can belong to a nonneighbor of the specified
event. Make disjoint switches for \(e_1,e_2\) in that order. The
distinctness and disjointness conditions cost \(O(s)\) choices per
switch. Requiring the middle edge to conflict with no edge of \(M\)
or earlier middle edge costs at most \(\mu s(s+1)\), leaving at
least \(\lambda s^2/2\) choices each time. The resulting matching
still satisfies the conditioning.

The two new middle edges belong to the output matching. Naming them
in order determines both switches, giving at most \(s^2\) preimages. The conditional probability is
at most \(p=4/(\lambda^2 s^2)\). Since \(4p(4\mu s^2)=1/2\), the
local lemma with parameter \(2p\) gives avoidance probability at
least \((1-2p)^{\mu s^3/2}=\exp(-O(s))\).
\end{proof}

The set \(Y\) depends on the forest labeling. We therefore check the
rectangle condition on the entire set \(R\) before choosing \(Y\).
Let \(M_i(x)\) be the rows of a zero-one matrix with \(O(n)\) rows
and columns, and let \(p_i(x)\in[0,1]\). If \(D_i=M_i-p_i\) satisfy
\begin{equation}\label{gram}
                   \sum_x D_i(x)D_j(x)=o(n)\qquad(i\ne j)
\end{equation}
uniformly, then every rectangle count differs from the sum of the
\(p_i(x)\) over that rectangle by \(o(n^2)\). The squared
norm of any sum of distinct rows of \(D\) is \(o(n^3)\), so the
estimate follows by Cauchy--Schwarz on the desired columns. We can
restrict the columns to \(Y\) afterwards.
\section{Reserving two sets of sums}\label{surplus}

Suppose that \(\ell=o(n)\), \(\beta\ge\delta n\), and a linear
number of edges have both ends of degree at most \(D\), for fixed
\(\delta>0\) and \(D\ge4\). Choose \(0<\omega<\min(\delta/4,1/10)\)
and put \(W=\lfloor\omega n\rfloor\), \(N=n+W\). We have enough
labels to work modulo \(N\), with \(W\) residues to spare.

We will keep an induced matching of \(s=\lfloor\sigma n\rfloor\)
edges until last. If the two ends of edge \(i\) already have sums
\(u_i,v_i\), giving it label \(y\) completes the sums \(u_i+y,v_i+y\).
We reserve disjoint sets \(C_1,C_2\) for these two sums. For this
to work we need the \(2s\) shifts \(u_i,v_i\) to be distinct, and
we need to label the rest of the graph without using \(C_1\) or
\(C_2\).

\subsection{Choosing the edges}
Let \(K\) be the connected graph induced by the nonleaves. We need
a linear induced matching of bounded degrees in \(K\), with no end
adjacent to a leaf of \(G\). Deleting the ends of any submatching
must leave every component of \(K\) with at least three vertices.

Start with a linear matching chosen greedily among the bounded-degree
edges of \(K\). Only \(o(n)\) candidate edges were lost by deleting
leaves. In the graph induced by vertices of \(K\)-degree at most \(D\),
discard matching edges within distance eight of a vertex with a leaf
neighbor. This costs \(o(n)\) edges.

Call \(ab\) safe if every component of \(K-\{a,b\}\) has at least
three vertices. An unsafe edge can be replaced locally. If deletion
leaves a two-vertex component, take its edge instead. It is safe
because all other components attach to the adjacent vertices \(a,b\).
Its ends have \(K\)-degree at most three. If no such
component occurs, some isolated vertex \(z\) remains. It has no leaf neighbor, so was adjacent to
both \(a,b\). Try \(az\). Again a two-vertex component supplies a
safe edge. Any new isolated vertex must have been adjacent to both
\(a,z\), so can only be \(b\). In that case only \(a\) joins the triangle
\(abz\) to the rest of \(K\), and \(bz\) is safe.

All replacements lie within distance six in the bounded-degree
graph, so they avoid leaf neighbors and have bounded multiplicity.
A linear disjoint family survives. Now fix \(D'>D\) large. Protect a
three-vertex path through each vertex of \(K\)-degree at least \(D'\),
discarding at most \(6Mn/D'\) candidates meeting the paths. Thin the
remaining edges to mutual endpoint distance at least six in the graph
induced by vertices of \(K\)-degree below \(D'\). This keeps linearly
many edges and makes the matching induced. Any component of order at
most two created by a simultaneous deletion would have degrees below
\(D'\), by the protected paths. It cannot touch two deleted pairs by
distance, or just one by safety.

Pass to a single degree type and orient the edges so the endpoint
degrees are \(P+1,Q+1\), with \(P,Q\ge1\). Take \(s\) such edges
for \(\sigma>0\) sufficiently small. Call the other \(k=P+Q\)
edges at each pair its spokes.

\subsection{Making the shifts distinct}
Delete the \(2s\) endpoints from \(K\) and take a spanning tree in
each remaining component. Their union \(T\), together with the \(s\)
chosen edges and the \(\ell\) leaf edges, extends to a spanning tree
of \(G\) using \(k_T\) spokes, since all other edges lie inside
components of \(T\). Counting tree edges gives
\[
                      n-1=e(T)+s+\ell+k_T .
\]

Of the \(\beta-W\) labels in \([N,m]\), give \(ks\) to the spokes.
At each pair we need a \(k\)-tuple of labels. Require all nonempty
subset sums within the tuples to be distinct nonzero residues, even
across different tuples. There are at least \((cn)^{ks}\) ordered
lists of tuples for some fixed \(c>0\). At each new coordinate the
new sums are mutually distinct by the choice of earlier entries
in that tuple. Avoiding zero and all old sums excludes \(O_k(s)\)
residues, each represented by at most \(M+1\) labels. This leaves
linearly many choices for small \(\sigma\).

Now forget the order of the tuples, keeping the order within each,
and permute them uniformly among the \(s\) pairs. The two endpoint
sums \(u_i,v_i\) give \(2s\) distinct shifts. The reason for imposing
the stronger subset condition is that a vertex in \(T\) may meet
\emph{both} ends of a chosen edge. Even then its contribution from
that pair determines the tuple.

\subsection{Labeling the forest}
Give the other \(h=\beta-W-ks\) high labels to nonspoke edges
outside the spanning tree. Exactly \(W+k_T\) edges other than spokes now remain
unlabeled outside the tree. Take \(g=\lfloor\tau n\rfloor\) of
these for guards, with \(\tau\ll\sigma\), and put \(j=W+k_T-g\).
Both \(h\) and \(j\) are linear. Mark the guard endpoints and all
leaf parents in \(T\), then form \(X,b,f\) as in Section~\ref{packing}.

Partition \([1,N-1]\) uniformly among the block labels \(A\),
the reserve \(R\), the other low labels outside the tree and the
leaf labels. Their respective sizes satisfy
\[
                   b+(s+f+g)+j+\ell=N-1.
\]
Permute the \(h\) high labels, \(j\) other low labels and \(\ell\)
leaf labels independently on their edges. Independently color the
residues for sums, using \(F,C_1,C_2\) each with probability
\(p=\omega/20\), and \(O\) otherwise. Delete the \(\ell\) leaf
labels from all four sets. We will use \(O\) for the blocks and
\(F\) for the late sums.

With high probability \(|O|>n\), since \((1-3p)N-n\) is linear.
By Lemma~\ref{sampling}, \(A,O\) satisfy~\eqref{flat} even after
the adjustment to prescribed sizes and the deletion of the
\(\ell=o(n)\) leaf residues.

A vertex of degree one in \(T\) outside \(X\) has a contribution
from a spoke tuple, a high label or one of the \(j\) low labels.
This gives the offset bound of Section~\ref{packing}. In
Proposition~\ref{asm} take \(R'=R\) and \(r=f+g\). Given \(R\),
at least \((p^2-o(1))|R|\) labels in \(R\) work for any one or two
distinct shifts, by Lemma~\ref{sampling}. This includes shift zero
because label and sum colors are independent. Since
\(r=O(\tau n)+o(n)\), taking \(\tau\ll p^2\sigma\) leaves \(s\)
labels for the induced matching.

\subsection{Pairing the last edges with labels}
On the full set \(R\) join \(i\) to \(y\) if
\[
                     u_i+y\in C_1,\qquad v_i+y\in C_2 .
\]
Before the deletion of leaf residues, every row and column has
density \(p^2+o(1)\), and two different rows have common-neighbor
density \(p^4+o(1)\), with high probability. In a column the \(2s\)
queries are distinct. For any two rows a site affects at most four
terms as the column varies, so bounded differences gives the estimates
simultaneously. This proves~\eqref{gram} with constant profile \(p^2\).
Deleting leaf residues costs at most \(2\ell\) entries per row or column.

Give each allowed pair both sums as colors. The number of occurrences
of a given color \(z\) is at most
\[
             |R\cap(z-\{u_i,v_i:1\le i\le s\})|
                  \le 2s|R|/(N-1)+o(n)
\]
simultaneously for all \(z\), by uniform sampling of \(R\) for the
fixed tuple family. In Lemma~\ref{match} take \(d=\rho=p^2/4\).
Since an edge carries two colors, choose \(\sigma\), then \(\tau\),
small enough that \(4|R|/(N-1)+o(1)\le\mu\). Deleting any \(f+g\)
columns preserves the required degrees and rectangle densities.
We obtain \(s!e^{-O(n)}\) completions.

Average separately for each unordered collection of tuples, as in
Section~\ref{completion}. Assigning the tuples to the chosen edges
restores the \(s!\) lost on forgetting their order. The labels on the spokes recover the collection. Hence we
have at least
\[
                n^{ks+b+f+g}\, h!\,j!\,\ell!\,s!\,e^{-O(n)}
                        = n^m e^{-O(n)}
\]
labelings, since \(ks+b+f+g+h+j+\ell+s=m\).
\section{Graphs with many leaves}\label{leaves}

Suppose \(\ell\ge\alpha n\) for some fixed \(0<\alpha<1/4\).
Call a vertex adjacent to a leaf a \emph{parent}. With linearly many
parents we can hold one leaf edge at each of several parents and
let the sum at a parent reuse a leaf's residue at a larger integer.
With \(o(n)\) parents we exploit instead the large sums forced by
many leaves at one parent.

\subsection{Choosing guards and leaf edges}
Write \(g=\lfloor\tau n\rfloor\) and \(s=\lfloor\sigma n\rfloor\),
with \(\tau\ll\sigma\) and \(\sigma\) sufficiently small.
An \emph{arm} is a path \(avu\) with \(u\) a leaf and \(d(v)=2\).
Distinct arms may share \(a\), but their pairs \(v,u\) are disjoint
for large \(n\).

Reserving just \(vu\) would leave \(v\) with one forest edge and
offset zero. Doing this for linearly many arms would violate the
offset condition of Lemma~\ref{bulk}. Instead, if there are linearly
many arms, take \(s\) of them for the last step and \(g\) others
for guards. Delete their pairs \(v,u\) and mark the attachment
vertices of the guard arms. The remaining graph is connected with linearly
many nonleaves. Take any spanning tree, restoring the arms to get
a spanning tree of \(G\). We label the first edges \(av\) of the
\(s\) chosen arms in advance.

Suppose there are only \(o(n)\) arms. If \(\beta\) is linear, take
\(g\) edges outside a spanning tree for guards and mark their ends.
If \(\beta=o(n)\), we first find linearly many disjoint paths of
length two. Let \(D\) be the vertices of a maximum packing
of such paths. Each component outside \(D\) has one or two vertices.
If the components send \(t_i\) edges to \(D\), then
\[
              \sum_i(t_i-1)=|D|-1+\beta-e(G[D]).
\]
If \(|D|=o(n)\), all but \(o(n)\) of the components therefore have
one edge to \(D\). Their vertices are leaves or belong to arms,
contradicting \(q>n/10^4\).

In this last case extend \(g+1\) disjoint paths to a spanning
tree. Contract these paths in the tree and root the resulting tree
at one contracted vertex. Take as guards the edges entering the
other \(g\) contracted vertices. On deleting the guards and undoing
the contractions, each component contains one chosen path. Mark
and retain the paths and guard endpoints. Trimming other leaves
preserves a path of length two in each component. We may also avoid
any prescribed \(o(n)\) parents by discarding paths meeting them
before the choice.

Write \(g_c=g\) for guards outside the spanning tree, and \(g_c=0\)
otherwise. Permute the \(\beta-g_c\) largest labels on the edges
outside the original spanning tree other than guards. If
\(\beta-g_c=o(n)\), mark all their endpoints. Otherwise this is a
permutation of a linear set with bounded multiplicity per residue.
By the averaging in Section~\ref{completion}, a positive fraction
of these permutations will work.

\subsection{A leaf at each of many parents}
Suppose there are linearly many parents. In the arm case we have
already chosen the \(s\) leaf edges to be held until last. In the
other case, linearly many parents have degree at least three. Take
one leaf edge at each of \(s\) such parents outside the retained
paths and guard endpoints. We call this the single-edge case.

Keep the leaves on the retained paths and the guard arms. Apart
from these and the \(s\) held leaves, remove all the original leaves.
We call the removed leaves \emph{frozen}, since we will fix their
labels before applying Lemma~\ref{bulk}. Their number is
\(L\ge\alpha n/2\). Let \(T\) be the tree left after removing the
frozen leaves, the held leaves and, in the arm case, the chosen and
guard arms. It has linear order. Form \(X,b,f\) as in
Section~\ref{packing}, retaining the tree guards.

Put \(N=n+g_c\). Table~\ref{tb:budget} partitions the remaining
labels \([1,N-1]\). Counting tree edges gives \(n-1=L+s+b+f\)
for single edges and \(n-1=L+2s+b+f+2g\) for arms. In both
cases the reserve \(R\) has size \(s+r\) as in Section~\ref{completion}.

\begin{table}[!ht]
\centering
\caption{Numbers of labels for the two choices of held leaves.}\label{tb:budget}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
 & frozen leaves \(H\)& blocks \(A\)& first arm edges & reserve \(R\)\\
\midrule
Single edges & \(L\)&\(b\)&0&\(s+f+g_c\)\\
Arms & \(L\)&\(b\)&\(s\)&\(s+f+2g\)\\
\bottomrule
\end{tabular}
\end{table}

Suppose the sum at a chosen parent before the last step is
\(j\bmod N\), with \(0\le j<N\). We want to give its held edge a
label \(y\) such that
\begin{equation}\label{lift}
                 j+y=N+c,\qquad c\in H_0\subseteq H ,
\end{equation}
where \(H\) labels the frozen leaves. The parent sum will be at
least \(N+c\), whereas the frozen leaf with the same residue has
sum \(c\). We need the \(c\)'s to be distinct.

Let \(Y\) be the \(s\) labels left from \(R\) for the held edges.
Call vertices other than the chosen parents and the frozen and held
leaves \emph{ordinary}. They include the retained leaves and both
new vertices on each guard arm. We reserve sets \(O,S\) for their
sums as in Table~\ref{tb:separate}. A late sum may also use the residue
of a label already spent from \(R\).

\begin{table}[!ht]
\centering
\caption{Separation of the five kinds of sums.}\label{tb:separate}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Vertices & Residues & Separation\\
\midrule
Frozen leaves & \(H\) & actual label below \(N\)\\
Ordinary vertices in selected blocks & \(O\) & distinct by the block matching\\
Late ordinary vertices & \(S\) or \(R\setminus Y\) & disjoint from \(O,H,Y\)\\
Held leaves & \(Y\) & one different unused label each\\
Chosen parents & \(c\in H_0\subset H\) & distinct totals at least \(N+c\)\\
\bottomrule
\end{tabular}
\end{table}

Two requirements determine the choice of the sets. We need many
labels at every step of Proposition~\ref{asm}, and afterwards many
pairs \(j,y\) satisfying~\eqref{lift}, with few pairs for each \(c\).
There is a particular restriction for small \(j\). We must have
\(N-j<y<N\). We therefore avoid very small \(j\) and save the
largest labels in \(R\) for the last step.

\subsection{Choosing the residue sets}
Put \(h=\alpha/32\). In Lemma~\ref{match} we shall use \(d=\rho=h/4\),
which fixes the conflict bound \(\mu\). Choose
\(\delta\ll h^2\), \(\delta'=\delta/100\), then
\(\sigma\ll\min(\alpha\delta,\mu)\) small enough for the available
parents, and finally \(\tau\ll\min(\sigma^3,\mu\sigma)\).
Write \(p=s/N\).

From \([1,N-1]\) choose disjoint uniform sets \(A,P_0,H_0\) of
sizes \(b,s,\lfloor hN\rfloor\). For single edges include a fourth
set \(Z\) of size \(s\) in this choice, and take a uniform set
\(S\subset A\) of size \(\lfloor s/3\rfloor\), with \(O=A\setminus S\).
For arms put \(O=A\). In the arm case \(P_0\) supplies the first
edge labels. In the single-edge case \(P_0,Z\) are sets of partial
sums and their labels go to frozen leaves.

Choose \(R\) uniformly from the unused labels in \(J=[(1-\delta)N,N)\).
Let \(H\) consist of all labels except those in \(A\), \(R\) and,
in the arm case, \(P_0\). In particular \(H_0\subseteq H\). The unused fraction
is bounded below in terms of \(\alpha\), so \(J\) has room for \(R\)
with high probability.

The intervals to be counted depend on the forest labeling, so we
need simultaneous estimates. Start with independent site colors
in the prescribed proportions, with a free class of probability \(p_f\). For single edges use
\(S,O\) as two colors whose union is \(A\). Independently mark each
site of \(J\) with probability \(|R|/(p_f|J|)<1\), so that a site
there is marked and free with probability \(|R|/|J|\).

Adjust the class sizes as after Lemma~\ref{sampling}, retaining the
marks. Among the free sites in \(J\) add or remove marks uniformly
to obtain exactly \(|R|\) marked sites. By symmetry their set has
the required law. With high probability the changes affect only
\(O(N^{0.7})\) sites, by bounded differences. Lemma~\ref{sampling}
gives~\eqref{flat} for the constant-density colors and an error
\(O(N^{0.8})\) for every one-variable interval test below, including
reflections \(c-y\). The main terms use the original probabilities.

We need \(j\) large enough that the error \(O(N^{0.8})\) is \(o(j)\).
For arms swap each member of \(P_0\) at most \(N^{0.96}\) with a
different label of \(H\setminus H_0\) in \([N/3,N/2]\), where there
is a linear supply. Update \(H\), call the new first-edge set \(P\)
and put \(S=P\). For single edges take
\(P=P_0\setminus[1,N^{0.96}]\) for partial sums. These \(o(N)\)
changes preserve~\eqref{flat}.
We use the finer interval estimates only for \(R,H_0\) and the
original \(P_0\). In particular, for \(j\le\delta N\),
\(|P\cap[1,j]|\le |P_0\cap[1,j]|\).

\subsection{From partial sums to a matching}
Permute \(H\) on the frozen leaf edges and, for arms, \(P\) on the
\(s\) first edges. For single edges we use \(P\) for the partial
sums at chosen parents in selected blocks. There are at most \(s\)
of them, and \(|P|=s-o(n)\). The ordinary block sums fit in \(O\)
because
\[
             b+f+1-s\le b-\lfloor s/3\rfloor=|O|.
\]
Here \(f=O(\tau n)+o(n)\). In the arm case all block sums fit in
\(A\), since \(T\) is connected, \(X\ne\varnothing\), and each block
has an edge to \(X\).

A forest leaf outside \(X\) has a random contribution from a frozen
leaf edge, a high label or a first arm edge. Guard attachments
are marked and every retained leaf lies in \(X\). A chosen parent
still in \(T\) had degree at least three in \(G\), and every other
such vertex had degree at least two. The offset estimate after
Lemma~\ref{sampling} now applies. On a guard
arm, putting a label of \(A\) on the first edge gives two different
shifts on the last edge, namely zero and that label.

To keep the top of \(R\) free, allow only labels in
\[
                  R'=R\cap[(1-\delta)N,(1-3\delta')N]
\]
at every reserve choice, including the guards. For a nonzero shift
require the late sum in \(S\) at an ordinary vertex, and in
\(Z\setminus[1,\delta'N]\) at a chosen parent. At shift zero use
the spent label itself. These sets avoid the block sums.
Only partial sums may share a residue with a frozen leaf or a late
ordinary sum. By~\eqref{lift} their final residues will lie in \(H_0\)
and their totals will exceed the corresponding leaf labels.

For one or two distinct nonzero shifts, excluding the initial interval
on each translate leaves at least \((\delta-5\delta')N-O(1)\) sites.
Before correction each has probability at least
\((p/(2\delta))(p/4)^2\) of giving a label in \(R\) and the required
colors on the translated sites, since the sites are distinct. A zero
shift imposes no extra test. As \(p\ge\sigma/2\), Lemma~\ref{sampling}
therefore leaves at least \(\eta n\) choices with
\(\eta=\sigma^3/1000\), even after the \(o(n)\) changes.
Choose \(\tau\) so small that \(10(r+1)\le\eta n\).
Proposition~\ref{asm} leaves \(s\) labels \(Y\) for the held edges.

We now have \(s\) distinct partial residues \(j\). For arms they
form \(P\). For single edges only parents in \(X\) or in missed
blocks can have \(j\notin P\). Since \(\gamma\ll\tau\), there are
\(O(\tau n)+o(n)\) such exceptions, all greater than \(\delta'N\),
either in \(Z\) or among the spent labels of \(R\).

\smallskip
\noindent\textit{Small partial sums.}
Take the \(j\le\delta N\) in increasing order. Each exceeds \(N^{0.96}\).
The initial number of \(y\in R\cap(N-j,N)\) satisfying~\eqref{lift} is
\[
           (j-1)\frac{|R|}{|J|}\frac{|H_0|}{N-1}+O(N^{0.8})
                  \ \ge\ \frac{hp}{2\delta}j .
\]
The two tested sites differ and \(N^{0.8}=o(j)\).
There are at most \(2pj\) members of \(P_0\) up to \(j\) by the
same interval estimate. Each earlier choice excludes its label and
its color \(c\), so earlier entries of \(P\) exclude at most \(4pj\)
choices. For \(j<\delta'N\) there are no earlier exceptions, and
\((N-j,N)\) misses \(R'\). For \(j\ge\delta'N\) the extra losses
from exceptions and spent labels total \(O(\tau n)+o(n)\le p\delta'N\).
With \(\delta<h/100\) we still have \(\Omega(j)\) choices.
If there are \(s_0\) small entries, their distinctness gives at least
\(c_0^{s_0}s_0!\) choices for a constant \(c_0>0\). Also
\(s_0\le2\delta s+O(\tau n)+o(n)\).

\smallskip
\noindent\textit{The remaining partial sums.}
Join \(j\) to an available \(y\) if \(c=j+y\bmod N\) is an unused
member of \(H_0\), and color the edge by \(c\). Since \(j>\delta N\),
we have \(j+y=N+c\) automatically.

Before deletions, every nonzero \(j\) has \(h|R|+o(n)\) neighbors
in \(R\), and every \(y\in R\) has \(hs+o(n)\) neighbors in \(P_0\).
Two different nonzero shifts have \(h^2|R|+o(n)\) common neighbors
in \(R\) by the three-site estimate. Thus~\eqref{gram} holds with
constant profile \(h\). Each color occurs at most
\(s|R|/N+o(n)\) times in \(P_0\times R\), by counting \(y\) with
\(c-y\in P_0\). The exceptional rows add at most \(O(\tau n)+o(n)\)
occurrences per color.

Deleting \(s_0\) colors costs at most \(s_0\) edges at each vertex
and at most \(s_0\min(|I_1|,|I_2|)\) edges in \(I_1\times I_2\).
After the row, column and color deletions, the minimum degree is at
least \(hs-2s_0-O(\tau n)-o(n)\). On rectangles with both sides at
least \(h(s-s_0)/4\) the density is at least
\(h-4s_0/(h(s-s_0))-o(1)\). By our choices
of \(\delta,\sigma,\tau\), these bounds and the color multiplicities
meet the hypotheses of Lemma~\ref{match}.
We obtain \((s-s_0)!e^{-O(n)}\) matchings. Including the small
entries gives \(s!e^{-O(n)}\) completions by~\eqref{factorials}.
The initial permutations and Proposition~\ref{asm} account for the
other labels in Table~\ref{tb:budget}.

\subsection{Few parents}
Suppose instead that there are \(o(n)\) parents. Several of the
held edges must now meet the same parent. We exploit the resulting
large sums at these parents, which can tie with only a few other
sums.

Choose parents \(v\in U\) and two groups of \(k_v\) leaves at each,
with \(t=\sum_{v\in U} k_v\) linear and \(t\le n/8\).
Write \(\ell_v\) for the number of leaves at \(v\). If some parent
\(z\) has linearly many leaves, use \(U=\{z\}\) and take
\(t\le\ell_z/4\). Otherwise choose \(K\to\infty\) so slowly that
\(K\) times the number of parents is \(o(n)\). At each parent with
\(\ell_v\ge K\) take \(k_v=\lfloor\ell_v/4\rfloor\), stopping when
\(t\ge\alpha n/10\). This is possible since the smaller parents
account for \(o(n)\) leaves and \(\max k_v=o(n)\). In either case
\(\min_{v\in U} k_v\to\infty\) and linearly many leaves remain.

Take tree guards or guards outside the tree as before, avoiding \(U\)
on the packed paths, and mark \(U\). When \(U=\{z\}\), we will need
a last tree edge missing \(z\). For tree guards take an edge of the
distinguished root path. Otherwise include any edge missing \(z\)
in the spanning tree, marking and retaining both ends. Such an edge
exists since \(G\) is not a star.

Permute \([1,t]\) on the first group of leaf edges and hold the second
group until the end. Remove both groups. Freeze the other leaves,
except those on the protected paths or the last edge chosen above,
then form \(X\) and the blocks. Put \(N=n-t+g_c\). The available labels are \(t+x\),
\(1\le x<N\). Subtract \(t\) from every sum before reducing modulo
\(N\), so a leaf labeled \(t+x\) has residue \(x\). Include the
translations at nonleaves in their offsets, omitting the held edges
at \(U\).

If \(L\) leaves were frozen, then \(n-1=L+b+f+2t\).
Partition \([1,N-1]\) uniformly into \(H,A,R\) of sizes
\(L,b,t+f+g_c\).
Permute \(H\) on these leaves. For the blocks use \(A\) as both
the label set and the set of allowed sums. As above, each block
has an edge to \(X\), and a forest leaf outside \(X\) receives a
random offset, since all vertices of \(U\) are marked. For late
sums use \(R\), restricting all reserve choices to
\[
                 R'=R\cap[N-\lfloor t/2\rfloor,N).
\]
For up to two distinct shifts the independent color calculation
gives linearly many choices, counting a zero shift with the input
just once. Lemma~\ref{sampling} preserves this bound after adjustment
to the prescribed sizes. Take \(\tau\) sufficiently small for Proposition~\ref{asm},
with \(s=t\) and \(r=f+g_c\).

None of the \(t\) remaining labels equals a finished sum outside
\(U\). Their residues lie in \(R\), disjoint from \(A,H\).
A leaf finished late has used its own label, and any nonleaf
outside \(U\) finished late has sum at least
\[
              (t+N-\lfloor t/2\rfloor)+(t+1)>t+N-1 .
\]
Only the original \(t\) leaves have sums at most \(t\).

When \(U=\{z\}\), finish the forest towards the protected edge
missing \(z\), leaving its component until last. As its label \(x\)
varies, the ultimate sum at \(z\) is \(B-x\) for a fixed \(B\),
since all other unused labels go to \(z\). That sum is at least
\(t(t+1)/2\). At most \(2m(m+1)/(t(t+1))=O(1)\) fixed sums can
be so large, and the two sums being finished have slope \(+1\).
Exclude these further equalities and permute the last \(t\) labels
freely.

Otherwise each sum in \(U\) will be at least \((t+1)\min k_v\).
At most \(t_0=m(m+1)/((t+1)\min k_v)=o(n)\) fixed sums are that
large. As in Section~\ref{dense}, list the held edges by parent
and replace their leaf endpoints cyclically by \(\lceil t/300\rceil\)
new vertices. The resulting bipartite graph is simple since
\(\max k_v=o(n)\). It has \(h=|U|+\lceil t/300\rceil\) vertices,
no isolated vertices or isolated edges, and
\(120(h+t_0)=(2/5+o(1))t\). Lemma~\ref{exchange}, with the actual
offsets at \(U\), gives \(t!e^{-O(n)}\) assignments avoiding the
forbidden sums. Split the new vertices back into leaves. In both cases the exponents
from the initial permutations, the forest and the last \(t\) labels
add to
\((\beta-g_c)+t+L+(b+f+g_c)+t=m\), as required.
\section{Long paths of degree-two vertices}\label{anchors}

Suppose \(\ell+\beta=o(n)\). Now there are few leaves and few
edges outside a spanning tree. Take \(N=n\). We cannot afford to
set aside two large sets of unused residues as in Section~\ref{surplus}.
Instead, we use a residue twice.

Two labels in \([1,N-1]\) whose sum is \(c\ne0\) modulo \(N\)
have integer sum \(c\) or \(N+c\). At certain vertices of degree two,
which we call \emph{anchors}, we fix one of these values in advance.
The last matching may use the other. For example, in
Figure~\ref{fg:anchors} the label \(9\) completes two sums,
each differing from an anchor sum by \(19\).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\foreach \x/\a/\b/\c in {0/15/17/{32=19+13},83/1/3/4}{
 \draw[ed] (\x,0)--node[above]{$\a$}(\x+33,0)--node[above]{$\b$}(\x+66,0);
 \node[dot] at (\x,0){}; \node[dot] at (\x+66,0){};
 \node[hub] at (\x+33,0){};
 \node[anchor=base] at (\x+33,-15){$\c$};}
\node[anchor=base,font=\footnotesize] at (74.5,24){Two anchors};
\draw[ed] (212,0)--node[above]{$4$}(251,0);
\draw[mov] (251,0)--node[above]{\color{deepgreen}$9$}(310,0);
\draw[ed] (310,0)--node[above]{$14$}(349,0);
\node[dot] at (212,0){}; \node[dot] at (349,0){};
\node[hub] at (251,0){}; \node[hub] at (310,0){};
\node[anchor=base] at (251,-15){$13$};
\node[anchor=base] at (310,-15){$23=19+4$};
\node[anchor=base,font=\footnotesize] at (280.5,24){Finishing a pair};
\end{tikzpicture}
\caption{With \(N=19\), the middle label \(9\) reuses both anchor
residues. The four sums at the open circles are distinct.}\label{fg:anchors}
\end{figure}

Choose a spanning tree and permute \([n,m]\) on the \(\beta\) edges
outside it. Mark their endpoints, the vertices of original degree
different from two and all neighbors of the latter. Since
\[
                \sum_{d(v)\ge3}(d(v)-2)=\ell+2\beta-2,
\]
the marks have total degree \(o(n)\). The unmarked vertices form
\(o(n)\) paths covering \(n-o(n)\) vertices. Cutting each into runs of
30 consecutive vertices and dropping the remainders gives
\(n/30-o(n)\) runs.

Choose \(\lambda>0\) small and set
\[
  a=\lambda e^{-5\lambda},\quad a_N=\lfloor aN-N^{0.9}\rfloor,\quad
  s=\lfloor\sigma N\rfloor,\quad g=\lfloor\tau N\rfloor,
  \qquad \tau\ll\sigma^3,\quad \sigma\ll a .
\]
The factor \(e^{-5\lambda}\) is the limiting probability that a
sampled pair shares neither a label nor its sum with another pair.
Take \(a+\sigma+\tau<1/30\). Select \(a_N\) anchors, \(s\) pairs of
adjacent vertices and \(g\) guard edges, each in the middle of a
different run. At each pair call the two outer edges spokes and
hold the middle edge until last.

Delete the anchors and the vertices of the pairs from the spanning
tree to form \(T\). The unused ends of each run ensure that every
component has at least three vertices even after cutting the guards.
Include the guard endpoints among the marks and form \(X\) as in
Section~\ref{packing}. The \(f\) edges within \(X\) include the
guards. Counting in turn the anchor edges, spokes, forest edges
and held edges gives
\begin{equation}\label{anchorbudget}
                       N-1=2a_N+2s+(b+f)+s .
\end{equation}

\subsection{Choosing the anchor sums}
Sample \(t=\lfloor\lambda N\rfloor\) independent uniform pairs
\((x,y)\in\res^2\). A pair occupies three positions, two labels
\(x,y\) and a sum \(x+y\) in a separate copy of \(\res\). Keep it
if \(x\ne y\), all three residues are nonzero and no other pair
occupies any of these positions. The disjointness is useful twice.
It allows arbitrary placement of the retained pairs on the anchors,
and it bounds the effect of changing one sampled pair.

For any valid pair a competitor satisfies one of five equations.
Either its first or second entry equals \(x\) or \(y\), or it has
the same sum. Each equation has \(N\) solutions and two have at most
one common solution. Hence there are \(5N+O(1)\) competitors, and the
pair survives with probability \(e^{-5\lambda}+O(1/N)\).

Write \(U,H\) for the occupied labels and sums of the retained pairs.
An occupied sum \(c\) is low or high according as the two labels
add to \(c\) or \(N+c\) as integers. For \(z,c\ne0\),
\begin{equation}\label{anchormarg}
\begin{aligned}
 \Pr(z\in U)&=2a+O(1/N),\\
 \Pr(c\in H_{\rm low})&=ac/N+O(1/N),\\
 \Pr(c\in H_{\rm high})&=a(1-c/N)+O(1/N).
\end{aligned}
\end{equation}
A prescribed label occurs in \(2N+O(1)\) possible pairs,
and the line \(x+y=c\bmod N\) contains \(c+O(1)\) low and
\(N-c+O(1)\) high pairs.

For any bounded number of distinct positions these probabilities
multiply up to additive error \(O(1/N)\). To see this, observe that
two prescribed positions determine a pair in at most two ways.
The probability that any draw covers two of them is therefore
\(O(1/N)\). For \(k\) separate hits, sum over the \((t)_k=t!/(t-k)!\)
choices of draws. Of the \(O(N^k)\) ways to realize the hits,
\(O(N^{k-1})\) have an unintended overlap. Unless a draw
hits two prescribed positions, overlap with an earlier draw specifies
a second position on the later one. For disjoint choices the union
of the competitor sets has size \(5kN+O_k(1)\), by the same
two-position bound. All other draws avoid it with probability
\(e^{-5k\lambda}+O_k(1/N)\). This proves the assertion, including
complements by inclusion-exclusion.

Deleting a sampled pair frees at most three positions. Each newly
retained pair needs one of these, and they are disjoint. Inserting
a pair has the same bound in reverse. Consequently the number
retained, of expectation \(aN+O(1)\), is \(aN+O(N^{0.7})\) with high
probability by bounded differences. Trim to \(a_N\) pairs and permute
them uniformly among the anchors, fixing the order of the two edges
at each anchor. Update \(U,H\) accordingly.

\subsection{The forest and the last matching}
Partition the nonzero labels outside \(U\) uniformly into \(B,R,A\)
of sizes \(2s,s+f,b\). Independently choose \(s\) residues \(F\)
uniformly outside \(H\) for the late sums, leaving \(O=\res\setminus(H\cup F)\)
for the blocks.

To apply Lemma~\ref{sampling} we make these choices by giving each
label and sum position an independent uniform priority in \([0,1]\).
Before trimming, divide the free labels by priority intervals of
lengths proportional to \(2s,s+f,b\), and select for \(F\) each
free sum of priority at most \(s/(N-a_N)\). By bounded differences
the sizes differ from their targets by \(o(N)\) with high probability.
Trimming and taking the exact quotas in priority order change only
\(o(N)\) positions.

Before these changes one draw or priority affects boundedly many
sites. The product estimate following~\eqref{anchormarg} applies to
the two copies, apart from their zero sites. The low and high
probabilities sum to \(a+O(1/N)\), independent of \(c\) to first
order. Hence \(A,O\) satisfy~\eqref{flat} after the changes.

Permute \(B\) on the spokes. Each forest leaf outside \(X\) has a
single fixed label from \(U\cup B\), different at different leaves.
Since \(|O|=N-a_N-s>|V(T)|=N-a_N-2s\), Lemma~\ref{bulk} applies.
For any one or two distinct shifts, at least \((1-o(1))\sigma^3N\)
labels of \(R\) give the required late sums in \(F\), by
Lemma~\ref{sampling}. Even at shift zero the label and sum are in
different copies. Take \(\tau\) small enough that
\(f\le\min(\sigma^3N/100,a^2s/2048)\). Proposition~\ref{asm}, with
\(R'=R\) and \(r=f\), leaves some \(Y\subseteq R\) of size \(s\).

\smallskip
\noindent\textit{Which labels can a pair take?}
For a spoke labeled \(j\), let \(L_j(x)\) indicate that an anchor
has the other integer sum of residue \(j+x\). We need a high
anchor if \(j+x<N\), a low one if \(j+x>N\), and \(L_j(x)=0\)
for \(j+x=N\). By~\eqref{anchormarg} these two probabilities are
given to first order by the same function
\[
                         w_j(x)=a\,|(j+x)/N-1|.
\]
A pair of spoke labels \(j,k\) accepts \(x\) precisely when
\(L_j(x)L_k(x)=1\). Its row in the matching matrix has profile
\(w_j(x)w_k(x)\), which varies with the column \(x\).

In sums over \(R\) we can replace products of two or four indicators
with distinct shifts by the corresponding profiles, at a cost of
\(o(N)\). For example, before trimming and quota correction, for
\(1\le x<N\) and four distinct nonzero \(j_i\),
\[
   \E\left[\one_R(x)\prod_{i=1}^4 L_{j_i}(x)\right]
       =p_R\prod_{i=1}^4 w_{j_i}(x)+O(1/N),
 \qquad p_R=\frac{(1-2a)|R|}{N-1-2a_N}=\frac{|R|}{N}+o(1).
\]
This tests one label and four different sums. A zero sum affects
at most four terms. Split the interval at \(x=N-j_i\) to specify
the required low or high marks. Lemma~\ref{sampling} bounds the
error by \(O(N^{0.8})\) over all \(O(N^4)\) tests before the \(o(N)\)
changes. We may include deterministic factors \(w_j(x)\) in these
tests. Expanding the centered products proves~\eqref{gram} for the
stated profiles, uniformly over the spoke assignments.

Outside the intervals of radius \(N/8\) about the two zeros
\(N-j,N-k\), the profile is at least \(a^2/64\). These intervals
remove at most \(|R|/2+o(N)\) columns, so every row has degree at
least \((a^2/128-o(1))|R|\). In a fixed column \(x\) at least
\((a/4-o(1))2s\) labels \(j\in B\) satisfy \(L_j(x)=1\), since
\(\int_0^1|t+x/N-1|\,dt\ge1/4\). This is the same test with \(j\)
variable. Pairing \(B\) uniformly gives at least
\((a^2/16-o(1))s\) neighbors in every column with high probability
by concentration under transpositions.

Take \(d=a^2/1024\). At most \(d|R|/8+o(N)\) columns are within
\(dN/32\) of either zero. On at least half of any \(ds\) columns
the profile is thus at least \(a^2d^2/1024\). By~\eqref{gram},
every rectangle with sides at least \(ds\) has density at least
\(\rho=a^2d^2/4096\). Restricting to \(Y\) preserves this estimate
and costs at most \(f\) neighbors per row.

Each allowed entry carries its two sum residues as colors.
Color \(z\) occurs at most
\[
                   |B\cap(z-R)|\le 2s|R|/N+o(N)
\]
times by the two label tests, which use different sites except
when \(2j=z\). As \(d,\rho\) depend only on \(a\), we may choose
\(\sigma\) small enough for the conflict bound and then \(\tau\)
for the forest completion. Lemma~\ref{match} gives \(s!e^{-O(n)}\)
matchings. The new sums have distinct residues in \(H\), and each
differs from the earlier sum of that residue by exactly \(N\).

It remains to count the anchor assignments themselves. A specified
ordered list of \(a_N\) pairs has probability at most
\[
              \frac{(t)_{a_N}}{a_N!}N^{-2a_N}\le 2^t N^{-2a_N}.
\]
This counts the choices of draws and the uniform order on the
anchors. Given the list and partition, a prescribed assignment
to the high edges and spokes has probability at most
\(1/(\beta!(2s)!)\). Averaging over partitions preserves this bound
given the list alone. Since all tests succeed with probability
\(1-o(1)\), we can keep one successful partition per triple of
assignments and obtain at least
\[
              N^{2a_N}\,\beta!\,(2s)!\,n^{b+f}\,s!\,e^{-O(n)}
                   =n^m e^{-O(n)}
\]
labelings by~\eqref{anchorbudget} and~\eqref{factorials}.
\section{Distinguishing the hubs}\label{hubs}

Consider \(K_{2,n-2}\). Write the labels in two columns, one for
each vertex of degree \(n-2\). Permuting each column gives many
ways to distinguish the row sums, but leaves the column sums
unchanged.

In the last case \(\ell=o(n)\) and, for each fixed \(t\), only
\(o(n)\) edges have both ends of degree below \(t\). Almost every
vertex has two neighbors in a small set of vertices of large degree,
which we call \emph{hubs}. We use these two edges as a row of the
array. To distinguish the hub sums we shall exchange labels on five
edges at a time without creating ties among the row sums.

\subsection{Two columns of labels}
\begin{lemma}\label{intervals}
For each of \(u\) rows fix an integer offset. Fill two columns
by permutations of two intervals of \(u\) consecutive integers.
For sufficiently large \(u\), at least \((u!)^2 e^{-O(u)}\)
fillings give distinct row sums modulo \(u+1\), including the offsets.
\end{lemma}
\begin{proof}
Put \(N=u+1\). By Eberhard \cite[Theorem~1.3]{Eberhard}, for
every \(f\in\res^N\) whose entries sum to the sum of the group
elements, at least \(c(N!)^3/N^{N-1}\) ordered triples of permutations
of \(\res\) sum pointwise to \(f\). We can take \(c>0\)
uniformly in \(f\), since the leading factor
\(\exp(-\sum_{x\in\res}|f^{-1}(x)|^2/(2N^2))\) is at least
\(e^{-1/2}\), and the theorem allows any sequence of admissible
vectors as \(N\) grows.

Take the negatives of the offsets and append one entry to give \(f\)
the required sum. Each interval misses just one residue. Translating
the three permutations by \(x,y,-x-y\) shows that a fraction \(N^{-2}\)
of the triples have these missing residues as their first two entries
in the extra row. Delete that row. The third column is forced, being
the negative of the row sums. The first two columns lift uniquely
to the intervals. Stirling's formula gives the stated bound.
\end{proof}

Some of the smallest labels will have been used by the time we
fill the columns. We can tolerate gaps at the start of the first
interval.

\begin{lemma}\label{holes}
There is an absolute constant \(C\) with the following property.
Delete any \(Z\) labels from \([1,E]\), with \(E\) sufficiently
large. For \(r>100CE\) the first \(2r\) remaining positive integers
can be placed in two columns of \(r\) specified rows in at least
\((r!)^2 e^{-O(r)}\) ways, with distinct row sums greater than \(E\).
\end{lemma}
\begin{proof}
Take \(C\) odd with \(3/C<\mu\) in Lemma~\ref{match} for
\(d=\rho=1/2\). Choose \(B_0=3E\) or \(3E+1\) so that
\(a=B_0-Z\) is even. The first \(a\) available labels lie in
\([1,B_0]\). After them come two consecutive intervals \(I,J\)
of length \(Ca\), followed by an even number of remaining labels.
They fit since \(100CE<r\).

Pair the first \(a\) labels with the multiples of \(C\) in \(I\).
A given sum occurs in at most \(B_0/C+1\le 2a/C+1\) pairs.
On the complete bipartite graph with equal sums conflicting,
Lemma~\ref{match} therefore gives \(a!e^{-O(a)}\) matchings.
Assign their pairs to the first \(a\) rows in \(a!\) orders.

All subsequent sums will exceed \(B_0+\max I\). For each nonzero
residue \(z\bmod C\), pair the labels of residue \(z\) in \(I\)
with those of the same residue in \(J\). The sums for different
classes are distinct modulo \(C\), since \(C\) is odd. The multiples
of \(C\) in \(J\) give the remaining residue zero by pairing the
first half with the second half. Split and pair the final interval
likewise. These last sums exceed all previous ones.

Each pairing after the first uses two arithmetic progressions of
equal length and common step. Translate and divide by that step,
then apply Lemma~\ref{intervals}. For a class of \(j\) specified
rows this gives \((j!)^2e^{-O(j)}\) fillings, with pairing in
order sufficient for bounded \(j\). The class sizes are \(a\)
for the first pairing and each nonzero residue, \(a/2\) for residue
zero and \(r-(C+1/2)a\) for the final interval. They sum to \(r\),
so Stirling's formula gives the count. Each pair uses a label above
\(B_0>E\).
\end{proof}

\subsection{The exceptional vertices}
Write \(e_t\) for the number of edges with both degrees below \(t\).
Choose \(D\to\infty\) so slowly that
\(D^{100}(1+\ell+e_{D^5})=o(n)\).
A hub is a vertex of original degree at least \(D\).
Remove all leaves and the endpoints of all edges counted by \(e_{D^5}\).
Continue removing any hub with fewer than a tenth of its original
neighbors left, and any nonhub with at most one neighbor left.
Write \(F\) for the removed vertices.

To prove \(\sum_{v\in F}d(v)=o(n/D^{60})\), let \(w\) be the
degree sum of the initial removals and \(J\) that of
the hubs removed later. At most \(J/10\) incidences of these hubs
lead to later or surviving vertices. Each nonhub removed after the
initial step started with at least two neighbors, all of degree at
least \(D^5\). Charging it to its first lost neighbor bounds the number
of such nonhubs by \(w+J/10\). Each has at most one later neighbor.
Counting the \(J\) incidences according as they lead to initial
vertices, earlier hubs, earlier nonhubs or later vertices gives
\[
                  J\le w+J/10+(w+J/10)+J/10 .
\]
It follows that \(J\le20w/7\), and the degree sum on \(F\) is at most
\(w+J+D(w+J/10)=O(Dw)\), as required since \(w\le\ell+2D^5e_{D^5}\).

Let \(H,W\) be the surviving hubs and nonhubs, respectively.
Henceforth a hub means a vertex of \(H\). We have \(h=|H|\le2Mn/D\), \(|W|=n-o(n)\) and each vertex of
\(W\) has at least two surviving neighbors, all in \(H\).
We regard the vertices of \(W\) as rows.

We label the \(b_F\) edges incident to \(F\) first, making every sum
in \(F\) either \(o(n)\) or greater than \(Dm\), the upper bound
for a row. Replace the outside ends of edges leaving \(F\) by separate
leaves. Delete those leaves and then repeatedly delete vertices of
current degree below \(D^6\). Orient deleted edges towards the later
endpoint. Use three intervals of length \(20(1+\sum_{v\in F}d(v))\)
starting at \(1,n/D^9,n/D^3\), rounded up. Edges inside the surviving core
use the top interval. A directed edge uses the middle interval if its head is
also deleted and had original degree at least \(D^{12}\). All other
edges use the bottom interval.

A core vertex receives at least \(D^6\) top labels. A deleted vertex
of degree at least \(D^{12}\) receives at least \(D^{12}-D^6\)
incoming middle labels. Both totals are at least \((1-o(1))D^3n\).
Other vertices of \(F\) receive fewer than \(D^{12}\) labels, fewer
than \(D^6\) of them middle labels, and have sum \(o(n)\).
As in Section~\ref{dense}, avoid ties in \(F\) at the last nonzero
coefficient in each comparison. The incidence sets are distinct.
At most \(2|F|\) ties and \(b_F\) used labels exclude choices at any
step, leaving at least \(b_F\) choices. This gives at least \(b_F!\)
assignments, all using labels \(o(n/D)\).

\subsection{Reserving edges at the hubs}
Give each hub \(k\) red edges whose labels stay fixed and two blue
edges, one of which will be used in an exchange.
Call a row meeting a red or blue edge \emph{special}. The other four
labels of each exchange come from \(L\) groups of four \emph{donor}
rows. Table~\ref{tb:ranges} gives the ranges we shall maintain.

We need enough rows to use up the remaining small labels, enough
donors to give each hub many choices, and enough red edges to keep
the hub sums above every donor sum. Let \(C\) be as in
Lemma~\ref{holes}, \(S=\lceil10M\rceil+10\) and \(U=10^6\).
Set aside \(r\) rows for the small labels and let \(B\) be the
largest label left after reserving two per ordinary row.
Choose \(\sigma>0\) small, then \(\chi\) small and finally \(k\)
a large integer, so that
\[
 \begin{gathered}
  r=\lfloor\sigma n\rfloor,\qquad L=\lfloor\chi n\rfloor,\qquad
  E=1000S^2UL,\\
  1000S^3\sigma<1,\qquad 100CE<r,\qquad k\ge10^9(M+1)^2/\chi^2 .
 \end{gathered}
\]

\begin{table}[!ht]
\centering
\caption{Sum ranges before and during the hub exchanges.}\label{tb:ranges}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Vertices & Sum & Can it change?\\
\midrule
Removed vertices \(F\)& \(o(n)\) or above \(Dm\) & No\\
Special vertices & \([2L,14L)\)& Only on a blue edge\\
Donors & \([14L,E)\)& Yes\\
Set-aside rows & \((E,2B)\)& No\\
Ordinary rows & \((2B,Dm]\)& No\\
Hubs \(H\)& At least \(12kL>E\)& Yes\\
\bottomrule
\end{tabular}
\end{table}

We can give each red or blue edge a unique owner. Orient \(G[H]\)
so that indegree and outdegree differ by at most one at each vertex,
by pairing odd vertices and taking Euler tours. Each hub with at
least \(4(k+2)\) neighbors in \(H\) chooses outgoing edges. Every
other hub has original degree at least \(D^5\), since one below
\(D^5\) has only hubs as surviving neighbors and at least \(D/10\)
of them. It therefore has at least \(D^5/11\) neighbors in \(W\).
Any \(j\) such hubs see at least \(jD^4/11\) rows. Hall's theorem
lets them choose \(k+2\) rows each, all distinct.

There are at most \(2M(k+2)n/D^5\) special rows, of total degree
\(O_M((k+2)n/D^4)\). Give their other unlabeled edges unused
labels up to \(n/D^2\), with at least the factorial of their number
in choices. All contributions at a special row apart from its chosen
edge now sum to \(o(n)\). Give red edges labels in \([12L,13L]\)
and blue edges labels in \([8L,10L]\), keeping labels and special
sums distinct. Since \(h=o(n)\), there are \(\Omega(n)\) choices
at every step. The fixed red labels keep every hub sum at least
\(12kL>E\).

\subsection{The donor rows}
Some degree \(2\le t\le S\) occurs at least \(n/(2S)\) times in
\(W\) outside the special rows and those meeting \(F\), by the degree
sum. Take \(5L\) such rows and assign to each a neighboring hub,
using each hub at most \(\lceil5L/2\rceil\) times. Hall's theorem
applies since every nonempty set of rows sees at least two hubs.
Group the rows assigned to each hub in fours, leaving at most \(3h\)
rows over. Keep \(L\) groups. Each has a parent hub, and no hub
is the parent of more than \(2L/3\) groups.

In each group call the four rows \(A_1,A_2,B_1,B_2\) and label
their edges to the parent by \(x_1,x_2,y_1,y_2\), respectively.
Choose all \(4L\) labels distinct in \([2L,7L]\), requiring also
that the \(L\) sums \(X=x_1+x_2\) be distinct. Choose the \(A\)
entries first and then the \(B\) entries. Each step has
\(\Omega(n)\) choices.

An exchange will replace one donor label by another label in
\([2L,10L]\). We separate the four row types by size. Within each
type the sums of the other \(t-1\) labels will be distinct multiples
of \(10^4\), and the initial full sums will be distinct.

For the first \(t-2\) positions choose distinct labels in
\([20jL,20jL+5L)\), \(1\le j\le t-2\). For the last position of type
\(i\), \(1\le i\le4\), use
\[
                 [100S^2ULi,\ 100S^2ULi+UL].
\]
The congruence leaves at least \(100L\) choices. Previously used
labels, partial sums and full sums of that type exclude at most
\(3L\) more. The four resulting ranges are disjoint subsets of
\([14L,E)\), even after exchanges.

\subsection{Filling the other rows}
Set aside \(r\) further untouched rows of degree \(t\). At each
of the \(u\) remaining ordinary rows choose two unassigned edges.
Such edges exist since every row has two surviving neighbors and
\(W\) is independent. Reserve the last \(2u\) labels for them, so
\(B=m-2u\). All \(Z=4tL+o(n)\) labels used so far are below \(E\),
and \(B\ge Z+tr\) by counting the unfilled positions.

For \(t=2\), Lemma~\ref{holes} fills the \(r\) rows set aside with
the first \(2r\) available labels. Their sums are in \((E,2B)\)
since \(Z+2r\le B\). For \(t\ge3\), at least \(n/(3S)\) ordinary
rows of degree \(t\) still need a label from \([1,B]\), whence
\(B\ge n/(3S)\). Use \(t\) consecutive intervals of length \(r\)
starting at \(2r\). All these labels are below \((t+2)r<B\), and
the sums lie between \(2tr>E\) and \(t(t+2)r<2B\). Permute the first \(t-2\) columns freely and use
Lemma~\ref{intervals} on the last two. In either case the number
of fillings is at least \((r!)^te^{-O(n)}\).

Assign the remaining labels of \([1,B]\) arbitrarily. Split the last
\(2u\) labels into two intervals and apply Lemma~\ref{intervals} to
the ordinary rows with the contributions already fixed there. Their
sums lie in \((2B,Dm]\). By~\eqref{factorials} we have at least
\(m!e^{-O(n)}\) labelings with all sums off \(H\) distinct.

\subsection{Changing the hub sums}
Process the hubs in a fixed order, keeping those already processed
distinct from one another and from all nonhubs. At the current hub
\(v\), at most one processed hub is tied with \(v\). As the graph
is simple, one of the two blue edges owned by \(v\) misses that hub.
Fix such an edge \(vw\). Its original label \(b\) is still in place.
Choose the \(A\) pair from an unused group \(i\) with parent \(P\),
and the \(B\) pair from another unused group \(j\) with parent \(Q\).
Both parents must differ from \(v\). Require either \(P=Q=w\)
or both parents different from \(w\).

Since the preceding exchanges used at most \(2h=o(L)\) groups,
at least \(L/3-o(L)\) unused groups have parent different from \(v\).
Of these, at least half have parent \(w\) or at least half have
parent different from \(w\). This gives at least \(L^2/64\) ordered
choices of \(i,j\) for large \(n\).

Retire both groups after use. Write \(X=x_1+x_2\) in group \(i\), \(Y=y_1+y_2\) in group \(j\),
and \(\Delta=y_2-b\). Figure~\ref{fg:hub} shows the exchange.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1pt,y=1pt,font=\small]
\draw[mov] (0,0)--node[lab]{$\movev{b}{y_2}$}(84,0);
\node[dot] at (0,0){}; \node[dot] at (84,0){};
\node[anchor=base] at (0,-14){$v$};
\node[anchor=base] at (84,-14){$w$};
\foreach \x/\z/\l/\r/\f/\g in {160/P/A/{i}/{\movev{x_1}{b}}/{\movev{x_2}{y_1}},
                               305/Q/B/{j}/{\movev{y_1}{x_1}}/{\movev{y_2}{x_2}}}{
 \draw[ed] (\x,24)--(\x+72,0)--(\x,-24);
 \node[dot] at (\x,24){}; \node[dot] at (\x,-24){}; \node[dot] at (\x+72,0){};
 \node[anchor=base east] at (\x-6,21){$\l_{1,\r}$};
 \node[anchor=base east] at (\x-6,-27){$\l_{2,\r}$};
 \node[anchor=base west] at (\x+79,-3){$\z$};
 \node[anchor=base] at (\x+38,23){$\f$};
 \node[anchor=base] at (\x+38,-28){$\g$};
}
\node[anchor=base,font=\footnotesize] at (0,-30){\(\Delta\)};
\node[anchor=base,font=\footnotesize] at (84,-30){\(\Delta\)};
\node[anchor=base west,font=\footnotesize] at (244,-17){\(b+y_1-X\)};
\node[anchor=base west,font=\footnotesize] at (389,-17){\(X-Y\)};
\end{tikzpicture}
\caption{The five labels before and after an exchange. Below
\(v,w,P,Q\) are the changes in their sums. Add the changes when
\(P=Q\) or \(P=Q=w\).}\label{fg:hub}
\end{figure}

The change at \(v\) is \(\Delta\). Those at \(w,P,Q\) add to zero,
since \(\Delta+(b+y_1-X)+(X-Y)=0\). Thus a common parent outside
\(vw\) absorbs \(-\Delta\), while for \(P=Q=w\) the sum at \(w\)
is unchanged. Using two groups lets us vary the change at either
parent while keeping that parent fixed.

First consider the rows. If \(w\) is special, its new sum avoids
the other special sums at a cost of \(O(kh)=o(L)\) choices of \(j\).
The incoming label at \(A_{1,i}\) is \(b\). Another row of that
type can tie it only with a donor label congruent to \(b\bmod 10^4\).
There are at most \(8L/10^4+2\) such labels, each excluding at most
one \(i\). For \(A_{2,i}\), fix \(i\) and vary \(j\). The incoming
label \(y_1\) varies injectively, and a tie requires another partial
sum within \(8L\) of its own. By the spacing there are at most
\(16L/10^4+2\) exclusions. The same bound holds for each \(B\) row
with \(j\) fixed. The four rows belong to different ranges, so these
tests exclude at most
\[
              \frac{8+3\cdot16}{10^4}L^2+o(L^2)
\]
ordered choices.

Write \(S_z\) for the sum at \(z\) just before the exchange.
The set \(\mathcal T\) of old hub sums and nonhub sums at least
\(12kL\) has size at most
\[
                     h+\frac{m(m+1)}{12kL}<10^{-6}L
\]
for large \(n\). Every changed nonhub stays below \(E\), so the
nonhub sums in this set are fixed. Require each changed hub to avoid
\(\mathcal T\). For \(v,w\) or \(P\), fix \(i\) and vary \(j\).
For \(Q\) when \(P\ne Q\), fix \(j\) and vary \(i\). In each of the
three configurations the relevant quantity is injective, by the
distinctness of the \(y_1\)'s, \(y_2\)'s or \(X\)'s. There are at
most \(1+3+4\) tests in all, costing at most \(8\cdot10^{-6}L^2\) choices.

It remains to compare the changed hubs. If \(w\) is processed, its
difference from \(v\) is unchanged and nonzero, or its own sum is
fixed and the preceding test applies. A common parent outside \(vw\)
has the opposite coefficient of \(y_2\), so for fixed \(i\) each
comparison with an endpoint excludes at most one \(j\).
For distinct parents and fixed \(j\), comparisons with an endpoint
use \(S_P-X\) and \(X\), of multiplicities at most \(h\) and one
as \(i\) varies. Comparing \(P\) with \(Q\) uses \(S_P-2X\), again
of multiplicity at most \(h\), since each fixed \(P\) gives at
most one \(i\) for a given value. We lose \(O(hL+L)=o(L^2)\) choices.
Hubs yet to be processed may still tie.

These exclusions leave at least \(L^2/128\) choices per hub.
On the five edges in Figure~\ref{fg:hub} the exchange sends
\((b,x_1,x_2,y_1,y_2)\) to \((y_2,b,y_1,x_1,x_2)\).
To undo it we need only the blue edge and the ordered groups,
at most \(2L^2\) choices per step. The ratio of final to initial
labelings is at least
\((L^2/128)^h/(2L^2)^h=256^{-h}\).
This gives \(p(G)\ge e^{-O(n)}\) in the last case and completes
the proof of Theorem~\ref{main}.
\section{The probability of avoiding ties}\label{extremal}

For a set \(\mathcal P\) of unordered vertex pairs, let
\(X_{\mathcal P}\) count the ties in a random labeling. If the ties were
independent rare events, we would expect \(-\log\Pr(X_{\mathcal P}=0)\)
to be close to \(\E X_{\mathcal P}\). For \(m/n\to\infty\) this
prediction is accurate enough to settle the extremal problem.

Let \(n_i\) count the vertices of degree \(i\) and \(f_i\) be the
density of a sum of \(i\) independent uniform variables on \([0,1]\).
The contribution of a degree pair will be governed by
\[
   c_{ij}=\int_{\mathbb R} f_i(x)f_j(x)\,dx\qquad (i,j\ge1),
   \qquad\text{except that } c_{11}=0,
\]
since two leaves cannot tie.

\begin{theorem}\label{profile}
Suppose \(m/n\to\infty\) and write \(R=R(n,m)\). Uniformly in the
graph and the set of pairs,
\begin{equation}\label{individual}
  -\log\Pr(X_{\mathcal P}=0)=\E X_{\mathcal P}+o(R)
    =\frac1m\sum_{\{u,v\}\in\mathcal P}c_{d(u),d(v)}+o(R).
\end{equation}
If \(m/\binom n2\) stays bounded away from one, then
\(-\log p(G)\sim-\log p(n,m)\) if and only if
\(n_2=n-\sqrt{2m}+o(n)\).
If \(m=\Omega(n^2)\), the law of \(X_{\mathcal P}\) is within \(o(1)\)
in total variation of the Poisson law of the same mean.
\end{theorem}

The errors are additive, even when the mean is \(o(R)\). Throughout
this section \(d=m/n\to\infty\). We first allow an error \(o(n^2/m)\)
and sharpen the estimate near the complete graph.

\subsection{The probability of a single tie}
Put \(p_{uv}=\Pr(s(u)=s(v))\). A common edge cancels
from the difference of the sums. What remains is a signed sum of
\(k=d(u)+d(v)-2\one_{\{uv\in E(G)\}}\) distinct labels.

\begin{lemma}\label{atoms}
For nonadjacent vertices of fixed degrees \(i,j\) we have
\(mp_{uv}=c_{ij}+O_{i,j}(1/m)\) as \(m\to\infty\), regardless
of the density.

Suppose now that \(d=m/n\to\infty\). If \(S\) is a sum of
\(1\le k\le4n\) labels drawn uniformly without replacement, with
prescribed signs, then
\begin{equation}\label{atom}
             \sup_z\Pr(S=z)=O\big(1/(m\sqrt{\min(k,d)})\big).
\end{equation}
The bound still holds after fixing one label if \(k\ge2\).
If \(m\sim n^2/2\), then uniformly for \(i,j\sim n\), adjacent or not,
\begin{equation}\label{local}
    mp_{uv}=c_{ij}+o(n^{-1/2})
       \le (1+o(1))\sqrt{3/(\pi n)},
\end{equation}
with asymptotic equality in the bound for \(i=j\).
\end{lemma}

\begin{proof}
Changing the sign of a continuous uniform summand merely translates
its distribution. For \(a\to\infty\), Fourier inversion gives
\[
  \|f_a\|_\infty\le\frac1{2\pi}\int_{\mathbb R}
       \left|\frac{\sin(t/2)}{t/2}\right|^a dt
       \sim\sqrt{\frac6{\pi a}},\qquad \|f_a'\|_\infty=O(1/a).
\]
For the derivative insert a factor \(|t|\). Both estimates follow by
scaling \(t\) by \(1/\sqrt a\) near zero, where the ratio is
\(1-t^2/24+O(t^4)\). Outside any neighborhood of zero its modulus
is bounded away from one and its fourth power is integrable even with
the extra factor. For even \(a\) the integral gives the density at the
center exactly. Thus \(c_{ij}=f_{i+j}(j)\) for \((i,j)\ne(1,1)\),
with the stated bound when \(i,j\sim n\) and equality to first order
when \(i=j\).

For independent integer labels we can pass to these densities by
rounding. Leave one label of coefficient \(1\) or \(-1\) to the end.
For an integer target \(z\), \(m\Pr(S=z)\) is the probability that
the required last label, divided by \(m\), lies in \((0,1]\).
Couple the other scaled labels with independent uniforms \(U\) by
using \(\lceil mU\rceil/m\). The required value moves by at most
\(k/m\). A second unit coefficient gives the continuous required
value a density bounded by one. Thus, up to \(O(k/m)\), the
probability in question is the continuous density at \(z/m\).
This argument also works after identifying some labels, provided two
unit coefficients remain, since the sum of the absolute coefficients
cannot increase.

For fixed \(i,j\) and nonadjacent vertices, rounding gives
\(c_{ij}+O_{i,j}(1/m)\) for \(m\) times the tie probability with
replacement, except for a pair of leaves. A tie and any given
repetition impose independent linear equations, so conditioning on
distinct labels changes that probability by \(O_{i,j}(m^{-2})\).
For leaves the conditional probability is zero.

To prove~\eqref{atom}, leave \(a=\min(k,\lfloor d\rfloor)\) labels
unexposed, reducing \(k\) by one first if a label was specified.
The probability that \(a\) independent draws are distinct and avoid
all exposed labels is at least \((1-k/m)^a=\Omega(1)\), since
\(ak/m=O(1)\) and \(k=o(m)\). Before this conditioning, the preceding estimate bounds
\(m\) times any atom by \(O(a^{-1/2}+a/m)=O(a^{-1/2})\), also
immediate for \(a=1\).

For \(i,j\sim n\) and \(m\sim n^2/2\) repetitions can no longer be
discarded. Take independent labels on the \(k\sim2n\) positions left
after cancellation. Let \(T\) be the tie event and \(Z\) the number
of equal pairs of labels. For each fixed \(r\ge0\),
\[
  B_r:=\E\binom Zr\longrightarrow\frac{4^r}{r!},\qquad
  m\E\left[\one_T\binom Zr\right]=c_{ij}B_r+O_r(1/n).
\]
Disjoint pairs contribute \((k)_{2r}/(2^r r!m^r)\) to
\(B_r\). A pattern on \(v\) positions with \(s\) nontrivial components
contributes \(O_r(k^v/m^{v-s})=O_r(n^{2s-v})\), and \(v>2s\)
for overlapping pairs.

Given the \(r\) equalities, each component gets an independent label.
The rounding error above is \(O(k/m)=O(1/n)\). The continuous sum and
the original difference of \(i\) and \(j\) uniforms have \(k-O_r(1)\)
terms in common. The other terms shift the argument of their common
density by \(O_r(1)\), which, by the derivative estimate, changes its
value by \(O_r(1/n)\). This includes the effect of canceling a common
edge and proves the estimate with the factor \(\one_T\).

Apply the two Bonferroni bounds to \(m\Pr(T,Z=0)\). First let \(n\)
tend to infinity at fixed truncation, then let the truncation grow.
Since \(\sqrt n\,c_{ij}=O(1)\), the bounds give
\(e^{-4}c_{ij}+o(n^{-1/2})\). Dividing by \(\Pr(Z=0)\to e^{-4}\)
proves~\eqref{local}.
\end{proof}

\subsection{Avoiding a set of ties}
Write \(L=-\log\Pr(X_{\mathcal P}=0)\). We show that
\[
             L=\sum_{\{u,v\}\in\mathcal P} p_{uv}+o(n^2/m).
\]
Put \(D=d\log\log d\). For the upper bound omit pairs meeting
the at most \(2m/D=o(n)\) vertices of degree above \(D\). By
Lemma~\ref{exchange}, reinstating them adds only \(o(n^2/m)\) to \(L\).

For each remaining pair specify all \(k\) labels in its difference
of sums. The tie is a disjoint union of these specifications. Call
an event prescribing a partial bijection a \emph{canonical event}.
Join two canonical events if they use a common position or label.
Lu and Sz\'ekely \cite{LS} prove that avoiding any family of
canonical events compatible with a given partial bijection cannot
increase its probability \cite[Theorem~3]{LS2}. Nonneighbors here
even have disjoint positions and labels. We use the local lemma
as stated before Lemma~\ref{match}.

Give each canonical event \(B\) specifying a tie the parameter
\(x_B=\Pr(B)\exp(Ak/d)\), for a fixed large \(A\). We claim that
the sum of the parameters through each position or label is at most
\(C_0/d\), where \(C_0\) is absolute and \(n\) is sufficiently large
in terms of \(A\). One position belongs to at most \(2n\) pairs of
vertices. For \(k<\sqrt d\) the exponential factor is \(1+o(1)\),
and for \(k\ge\sqrt d\) we have
\[
           \frac{\exp(Ak/d)}{\sqrt{\min(k,d)}}
                \le d^{-1/4}(\log d)^{2A}.
\]
Thus~\eqref{atom} gives the claim for positions. A given label occurs
among the \(k\) positions with probability \(k/m\). Applying the
conditional bound in~\eqref{atom} and summing over pairs gives at most
\[
   O\left(\frac{n^2}{m^2}
   \left(\sqrt d+2D d^{-1/4}(\log d)^{2A}\right)\right)=o(1/d).
\]
Here \(k\ge2\) for any possible tie.

Each neighbor of \(B\) shares a position or a label with \(B\).
As \(\max x_B=o(1)\), the product of \(1-x_{B'}\) over these neighbors
is at least \(\exp(-4C_0k/d)\). Choose \(A>4C_0\). The local lemma
now gives \(L\le(1+o(1))\sum x_B+o(n^2/m)\), including the discarded
pairs. The terms with \(k\ge\sqrt d\) sum to \(o(n^2/m)\), and for
the others we have multiplied the probabilities by \(1+o(1)\).
This proves the upper bound.

\subsection{Forcing one tie}
For the reverse inequality, order the pairs in \(\mathcal P\)
whose degrees are both at most a fixed \(K\). We show that avoiding
earlier ties can lower the probability of the next one by only
\(o_K(1/m)\). Related permutation estimates appear in \cite{LS2,PS}.
Here a tie may involve all \(2K\) labels, and we must count how often
imposing it spoils an earlier inequality.

Let \(\mathcal S\) be the event of avoiding all earlier ties. For any
canonical event \(B\) on at most \(6K\) positions,
\begin{equation}\label{conditional}
 \Pr(B\mid\mathcal S)\le
      \Pr(B)\prod_{B'\in\Gamma(B)}(1-x_{B'})^{-1}
      \le 2\Pr(B).
\end{equation}
To see this, drop the earlier neighbors \(\Gamma(B)\) from the conditions
in the numerator and use negative dependency. Restoring them in the
denominator costs the indicated product by the conditional local
lemma bound, since their parameters sum to \(O_K(1/d)\).
The same inequality holds for a test making at most \(6K\) queries
to the labeling or its inverse, even adaptively. Each possible
record of queries and answers is a canonical event, and the records
are disjoint.

Fix an assignment \(a\) on the \(k\le2K\) positions of the next tie
\(E\) that makes the sums equal. To impose \(a\) on a labeling \(\pi\),
take the positions in order and swap each entry with the desired label.
The result \(\pi_a\) is uniform subject to \(a\) for uniform input,
and independent of the list of swap partners. In fact we may undo the
swaps from any labeling satisfying \(a\). The partner at step \(i\)
can be any position except the first \(i-1\) fixed ones, including
the position itself. Each output has \((m)_k\) preimages. Counting
just the inputs in \(\mathcal S\) whose outputs stay in \(\mathcal S\)
therefore gives
\[
 \Pr(a\mid\mathcal S)\ge
  \Pr(a)\big[1-\Pr(\pi_a\notin\mathcal S\mid\pi\in\mathcal S)\big].
\]

An earlier tie \(F\) created by the swaps must meet a fixed position
or a swap partner. Testing whether \(F\) is touched and true in the
output takes at most \(2k+2K\) queries. By~\eqref{conditional} we can
bound its probability under \(\mathcal S\) by twice the unconditional
probability. Now sum over \(a\). The identity
\[
               \sum_a\Pr(a)\Pr(\pi_a\in F)=\Pr(E\cap F)
\]
removes the dependence on the particular labels forced. Thus each of
the \(O_K(n)\) earlier ties meeting a fixed position costs at most
\(2\Pr(E\cap F)\). For the other \(O(n^2)\) ties we can multiply
this bound by \(2Kk/(m-k+1)\), the upper bound on the probability
of a partner meeting \(F\), by independence of partners and output.

Two distinct tie equations are linearly independent for \(n>4\).
A relation among at most four vertex incidence rows has coefficients
satisfying \(a_u+a_v=0\) on every edge, and one of the coefficients
is zero outside the support. Connectedness forces all to vanish.
Expose the labels involved except for two with independent columns.
At most one ordered completion works, so
\(\Pr(E\cap F)=O_K(1/m^2)\). We obtain
\[
      \Pr(E\mid\mathcal S)\ge\Pr(E)-O_K(n/m^2+n^2/m^3)
                            =\Pr(E)-o_K(1/m).
\]
Multiply the successive avoidance probabilities. By~\eqref{atom}
the pairs omitted from the order contribute \(O(n^2/(m\sqrt K))\)
to the mean. Dividing by \(n^2/m\) and letting \(n\), then \(K\),
tend to infinity proves the asserted estimate for \(L\).

\subsection{How many degree-two vertices can there be?}
For each fixed \(K\), Lemma~\ref{atoms} replaces \(mp_{uv}\) by
\(c_{ij}+o(1)\) for nonadjacent vertices of degrees \(i,j\le K\).
The at most \(Kn\) adjacent pairs of these degrees have total
probability \(O(Kn/m)\). For the other degrees, \(mp_{uv}\)
and \(c_{ij}\) are \(O(1/\sqrt K)\) for large \(n\).
Letting \(K\) grow proves~\eqref{individual} up to \(o(n^2/m)\).

Among the \(c_{ij}\), the unique maximum is \(c_{22}=2/3\), separated
from the rest by a fixed gap. The triangular density gives
\(c_{22}\), and \(c_{1j}=1/j!\) for \(j\ge2\).
Convolution with the uniform density strictly decreases the \(L^2\)
norm by averaging distinct translates. For \(i,j\ge2\) with at
least one degree larger than two, Cauchy--Schwarz therefore gives
\(c_{ij}\le\|f_2\|_2\|f_3\|_2<c_{22}\).

Take all pairs and suppose \(m/\binom n2\) is bounded away from one.
If \(l\) vertices have degree at most \(K\), then
\[
  m\le\binom{n-l}2+Kl,\qquad l\le n-\sqrt{2m}+o(n).
\]
The term \(Kl\) is \(o(m)\) for fixed \(K\). Hence
\[
      -\log p(G)\le(1+o(1))\frac{(n-\sqrt{2m})^2}{3m}.
\]
Equality to first order holds precisely when
\(n_2=n-\sqrt{2m}+o(n)\). A linear shortage of degree-two vertices
loses a fixed fraction of the bound by the gap below \(c_{22}\),
while the discarded contribution is arbitrarily small on taking
\(K\) large.

Choose the least \(u\ge4\) with \(\binom u2+2(n-u)\ge m\). Join
\(n-u\) new vertices to the same two vertices of a clique of order
\(u\). Remove the excess \(r<u-3\) edges within a set of \(O(\sqrt u)\)
other clique vertices. This preserves connectedness and gives
\[
      u^2-2m=5u-4n+2r,\qquad u=\sqrt{2m}+O(1+n/\sqrt m).
\]
The graph attains the bound. We shall use the same construction
when the density tends to one.

\subsection{Near the complete graph}
Suppose \(m\sim n^2/2\). Now \(R\to0\), so the error \(o(n^2/m)\)
is too large. On the other hand, ties are rare enough that it
suffices to estimate intersections of two at a time.

Write \(\Delta=\binom n2-m\), \(z=n-\sqrt{2m}\) and
\(\alpha=(\Delta/n^2+1/n)^{1/4}\). Then
\(\Delta/n=z-z^2/(2n)-1/2\) and
\(R=\Theta(n^{-1/2}+(\Delta/n)^2/m)\).
Call degrees below \(\alpha n\) low and those above \((1-\alpha)n\)
high. The number \(l\) of low vertices is \(O(\Delta/n)\) by summing
degree deficits. Counting missing edges at them only once gives
\[
       \Delta\ge l(n-1-\alpha n)-\binom l2,\qquad
       l\le (1+o(1))\Delta/n .
\]

For pairs of high vertices, the error in replacing \(mp_{uv}\)
by \(c_{ij}\) is \(o(n^{-1/2})\) by~\eqref{local}. For low pairs
the same truncation at \(K\) as before costs
\(O(l^2/(m\sqrt K))+o_K(l^2/m)+O_K(n/m)\) in the mean, hence \(o(R)\)
on letting \(n\), then \(K\), tend to infinity. Each remaining pair
has \(k\ge\alpha n-2\) and meets one of \(O(\Delta/(\alpha n))\)
vertices that are not high. By~\eqref{atom} and the density bound,
these pairs contribute at most
\(O((\Delta/n^2)\alpha^{-3/2}n^{-1/2})=o(n^{-1/2})\) to either sum.
This proves the second equality in~\eqref{individual}.

For the first equality, keep only the high pairs and the low pairs.
The sums of intersection probabilities for two high ties, two low
ties, and one of each are respectively
\[
               O(1/n),\qquad O(l^4/m^2),\qquad
               O(n^{-1/2}l^2/m).
\]
Two low ties still cost \(O(1/m^2)\), since their independent
equations involve at most \(4\alpha n=o(m)\) labels.
For the other estimates first take independent labels on the at most
\(4n\) positions, since conditioning on distinctness costs a bounded
factor. For each high tie choose a vertex exclusive to it. Leave its
edges to vertices outside the two pairs unexposed. These sets are
disjoint, each consists of \(\Theta(n)\) edges and each enters just
one equation. Hence each high tie costs \(O(1/(m\sqrt n))\) even
if we first require a low tie, which costs \(O(1/m)\).

The three bounds sum to \(O(R^2)\), and the mean is \(O(R)\).
It follows that \(\Pr(X_{\mathcal P}>0)=\E X_{\mathcal P}+o(R)\).
Taking logarithms proves~\eqref{individual}.

For all pairs, the low vertices contribute at most
\((\Delta/n)^2/(3m)+o(R)\) by the maximum of \(c_{ij}\), and the high
ones at most \((1+o(1))\sqrt{3/(\pi n)}\) by~\eqref{local}.
Together these bounds give \(R+o(R)\). The clique construction has
\(z+O(1)\) vertices of degree two, and all but \(o(n)\) vertices
belong to the clique and have the same degree. By the equality case
of~\eqref{local}, it attains both bounds up to \(o(R)\). This proves
Theorem~\ref{rate}, by passing to subsequences of convergent density.

\subsection{The number of ties}
To recover the distribution from avoidance probabilities, mark each
pair in \(\mathcal P\) independently with
probability \(1-t\), where \(0\le t\le1\). Compute the probability
of no marked tie first given the labeling, then given the marks.
By uniformity in~\eqref{individual},
\[
  \E t^{X_{\mathcal P}}
  =e^{o(R)}\prod_{\{u,v\}\in\mathcal P}\big(t+(1-t)e^{-p_{uv}}\big)
  =\exp\big(-(1-t)\E X_{\mathcal P}+o(R)\big),
\]
since \(\sum p_{uv}^2=O(n^2/m^2)=o(R)\). If \(m=\Omega(n^2)\), the
means are bounded. Along any subsequence with limiting mean
\(\lambda\), the generating functions converge to that of
\(\operatorname{Poisson}(\lambda)\). Truncating the tails gives
convergence in total variation. The Poisson laws with the original
means have the same limit, completing Theorem~\ref{profile}.
\section{Concluding remarks}

Can we extend an antimagic labeling by one edge? More precisely,
let \(H\) be a connected antimagic graph with \(n\ge6\) vertices and
\(m\) edges. Prescribe a missing edge or a new leaf at a given vertex.
Does \(H\) have an antimagic labeling that stays antimagic when the
prescribed edge receives \(m+1\)? Deleting a cycle edge or a leaf
would then reduce the conjecture by induction to orders at most six.

The restriction on \(n\) is needed. To extend \(P_5\) at an end,
its labels must alternate between \(\{1,4\}\) and \(\{2,3\}\)
to avoid an internal sum of \(5\). Of the four orders up to reversal,
\(1342,1243,2134,3124\), only \(1342\) is antimagic. Its internal
sums are \(4,7,6\), so adding \(5\) at either end creates a tie.

\goodbreak
For a fixed antimagic labeling draw \(v\to w\) if \(s(w)=s(v)+m+1\).
The arrows form disjoint paths of orders \(r_1,\ldots,r_k\), including
isolated vertices. By positivity,
\[
 m(m+1)=\sum_v s(v)>(m+1)\sum_i\binom{r_i}{2}
 \ge \frac{m+1}{2}\left(\frac{n^2}{k}-n\right).
\]
Thus more than \(n^2/(2m+n)\) vertices have no outgoing arrow.
Any two nonadjacent ones can be joined with label \(m+1\).
For \(m=O(n)\) this permits \(\Omega(n^2)\) insertions, though
possibly missing the prescribed one.

\goodbreak
Hughes \cite[\S6]{Hughes} asks whether \(P_n\) minimizes \(a(T)\)
among trees of order \(n\) for every \(n\ge4\). Since paths are
antimagic, this would settle the conjecture for trees.
In view of Theorem~\ref{main}, is there a constant \(\gamma>0\) such that
\[
   p(P_n)=\exp(-\gamma n+o(n)),\qquad
   p(T)\ge\exp(-\gamma n-o(n))
\]
uniformly over all \(n\)-vertex trees \(T\)?

The path does maximize the expected number of ties to first order.
Fix \(K\ge2\). Nonadjacent pairs of degrees at most \(K\) contribute
at most \(n/3+o_K(n)\) by Lemma~\ref{atoms} and
\(c_{ij}\le c_{22}=2/3\), with equality to first order on \(P_n\).
Adjacent pairs contribute \(O(1)\) \cite[proof of Theorem~12]{Haslegrave}.

Of the \(O(n^2/K)\) remaining pairs, those involving at most \(m/2\)
labels after cancellation tie with probability at most \(2/m\) by
exposing one label last. Otherwise one degree exceeds \(m/4\), so
its sum exceeds \(m^2/32\). A tie requires the other degree to exceed
\(m/32\), leaving only \(O(1)\) pairs. Let \(K\) tend to infinity.
The difficulty is to pass from this comparison of means to the
probability of no ties.

\subsection*{AI statement}
The author used AI models throughout this work.
GPT-6.2 Astra and Gemini 4 Carbon assisted with the proofs, and
Claude Opus 5.5 assisted with the review.
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\end{document}